\documentclass[preprint,12pt,nopreprintline]{elsarticle}
\usepackage{lmodern}
\newsavebox{\paperbox}
\newcommand{\fitpaper}[1]{%
  \sbox{\paperbox}{#1}%
  \ifdim\wd\paperbox>\linewidth
    \resizebox{\linewidth}{!}{\usebox{\paperbox}}%
  \else\usebox{\paperbox}\fi}
\AtBeginDocument{\lefthyphenmin=3\righthyphenmin=3\hyphenpenalty=950\widowpenalty=8000\clubpenalty=8000}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Kang Liu},pdftitle={The Confidence Cost of IID Stepsizes in Quadratic Optimization}}
\mathtoolsset{showonlyrefs=true}
\journal{Journal of Mathematical Analysis and Applications}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\biboptions{sort&compress}
\newcounter{algorithm}
\begin{document}
\begin{frontmatter}
\title{How Confidence Limits Acceleration with IID Stepsizes}
\author[xjtu,cfar]{Kang Liu\corref{cor1}}
\ead{kanyo@foxmail.com}
\cortext[cor1]{Corresponding author.}
\affiliation[xjtu]{organization={School of Future Technology, Xi'an Jiaotong University},city={Xi'an},country={China}}
\affiliation[cfar]{organization={Centre for Frontier AI Research (CFAR), A*STAR},country={Singapore}}
\begin{abstract}
On strongly convex quadratics, gradient descent matches the Chebyshev asymptotic rate when inverse stepsizes are independent draws from the arcsine law. Let $\kappa$ be the ratio of the known spectral bounds. At fixed accuracy and a fixed failure probability below $1/2$, the arcsine rule requires $\Theta(\kappa)$ steps in the worst case even in one dimension.
For independent and identically distributed (IID) stepsizes, we determine the optimal budget up to absolute constant factors. We require the distance to the minimizer to fall to at most $\varepsilon$ times its initial value with probability at least $1-\delta$ on each fixed quadratic. The common law may depend on the spectral bounds, budget, $\varepsilon$, and $\delta$.
For $\kappa\ge2$, $H=\log(1/\varepsilon)\ge1$, and $D=\log(1/\delta)\ge1$, the optimal budget is $\Theta(\min\{\kappa H,\sqrt{\kappa H\max\{H,D\}}\})$ in arbitrary finite dimension.
We cap the stepsize and reweight the arcsine law, switching to a constant step at very high confidence. With probability at least $1-\delta$, one sequence controls the full spectrum from the prescribed step onward. A matching lower bound requires only one curvature chosen before sampling.
For fixed $H,D\ge1$, the optimal per-instance IID budget exceeds the Chebyshev budget by a factor bounded away from one as $\kappa$ grows.
\end{abstract}
\end{frontmatter}
\nocite{*}

\section{Introduction}\label{sec:1}

On strongly convex quadratic problems, gradient descent can achieve acceleration through the choice of stepsizes alone.
Suppose the eigenvalues of the Hessian lie in a known interval $[m,L]$, where $0<m<L$, and let $\kappa=L/m$ denote the worst-case condition number.
For $\kappa\ge2$ and $0<\varepsilon\le e^{-1}$, the best constant stepsize requires $\Theta(\kappa\log(1/\varepsilon))$ iterations in the worst case to reduce the distance to the minimizer to a fraction $\varepsilon$ of its initial value.
Stepsizes chosen in advance from the roots of a scaled Chebyshev polynomial reduce this count to $\Theta(\sqrt\kappa\log(1/\varepsilon))$ \cite{young1953,agarwal2021}.

Independent and identically distributed (IID) stepsizes can match the asymptotic rate of the Chebyshev method \cite{kalousek2017,apArcsine}.
Suppose that at each iteration we draw the inverse stepsize independently from the arcsine distribution on $[m,L]$.
For each fixed quadratic problem and each starting point other than the minimizer, the geometric mean contraction factor over the first $n$ iterations converges almost surely to
\begin{equation*}
R_{\mathrm{acc}}=\frac{\sqrt\kappa-1}{\sqrt\kappa+1}.
\end{equation*}

This limit describes a fixed problem as $n\to\infty$. At a finite budget, two sequences from the same law can leave very different errors.
How many steps does the arcsine rule need to reach a prescribed accuracy with high probability?

Altschuler and Parrilo \cite[Theorem~5.2]{apArcsine} give a nonasymptotic probability bound for the arcsine rule.
Setting the tolerance for the log contraction factor to $\eta=1/\sqrt\kappa$ in their bound gives a sufficient iteration count of
\begin{equation*}
O\left(\frac{d\kappa}{\delta}
+\sqrt\kappa\log\frac1\varepsilon\right)
\end{equation*}
for relative accuracy $\varepsilon$ with probability at least $1-\delta$. Here $d$ is the dimension and $\delta$ is the allowed failure probability.\footnote{For $x_0\ne x^\star$, the contraction factor after $n$ iterations is $(\|x_n-x^\star\|_2/\|x_0-x^\star\|_2)^{1/n}$. If $n\ge(\pi^2+o_\kappa(1))d/(\delta\eta^2)$, the probability that this factor is at least $e^\eta R_{\mathrm{acc}}$ is at most $\delta$ \cite{apArcsine}. For our choice of $\eta$, we have $-\log(e^\eta R_{\mathrm{acc}})\ge1/\sqrt\kappa$, so the implied constant is absolute.}

For fixed $d,\varepsilon,\delta$, this bound grows linearly with $\kappa$, whereas Chebyshev stepsizes need only $O(\sqrt\kappa)$ iterations deterministically.

Does this gap come from the analysis or from the arcsine rule itself?
For fixed $\varepsilon\in(0,1)$ and $\delta\in(0,1/2)$, we show that the original arcsine rule requires $\Theta(\kappa)$ iterations in the worst case over one-dimensional quadratics as $\kappa\to\infty$ (Proposition~\ref{proposition:arcsine}).
In this test the algorithm knows the bounds $m$ and $L$, but the actual curvature is unknown.

\emph{If we can choose the stepsize distribution to suit the target accuracy and confidence, how many iterations does gradient descent with IID stepsizes need in the worst case?}

For each candidate budget, we allow the algorithm to choose a distribution using only the budget, the spectral bounds, $\varepsilon$, and $\delta$.
The same distribution must achieve the target at the prescribed iteration with probability at least $1-\delta$ for each fixed quadratic objective and starting point, in any finite dimension.
Write $H=\log(1/\varepsilon)$ and $D=\log(1/\delta)$.
For $\kappa\ge2$ and $H,D\ge1$, Theorem~\ref{theorem:iid} gives the optimal high-probability iteration complexity
\begin{equation*}
\Theta\left(
\min\left\{\kappa H,\sqrt{\kappa H\max\{H,D\}}\right\}
\right).
\end{equation*}
The implied constants are absolute and independent of the dimension.
When $D\le H$, a suitable IID distribution matches the order of the deterministic Chebyshev budget.
For $H<D<\kappa H$, the optimal budget grows as the square root of $D$ at fixed $\kappa$ and $H$.
Once $D\ge\kappa H$, even the best IID rule requires as many iterations, up to constant factors, as the best constant stepsize.

Our upper bound uses a cap on the stepsize and a reweighted arcsine law, with a switch to a constant stepsize at very high confidence.
With probability at least $1-\delta$, the same sequence meets the target for all curvatures at the prescribed step and every later step.
Conversely, for any budget below the lower bound in Theorem~\ref{theorem:iid}, every candidate IID law fails with probability greater than $\delta$ on some one-dimensional quadratic chosen before sampling. The law may even allow negative stepsizes.

How much does requiring a common law cost? For $\delta<1/2$, independent draws from laws that may vary across iterations attain the exact Chebyshev budget for the per-instance guarantee, and no smaller budget is feasible.
For fixed $\varepsilon\in(0,1)$ and $\delta\in(0,1/2)$, the optimal per-instance IID budget exceeds this benchmark by a factor bounded away from one as $\kappa$ grows (Proposition~\ref{proposition:gap}).
As confidence increases, the cost of a common law can grow to a factor of order $\sqrt\kappa$ (Corollary~\ref{corollary:independence}).

\newpage
\subsection{Related work}\label{sec:1.1}

\paragraph{Predetermined stepsizes}
On quadratics the inverse Chebyshev stepsizes are the roots of the error polynomial \cite{young1953}. Reordering preserves the final iterate. Agarwal et al.~\cite{agarwal2021} used a fractal order to limit intermediate amplification.
For general smooth convex problems, the Silver schedules of Altschuler and Parrilo \cite{apSilverStrong,apSilverSmooth} provide a benchmark for predetermined stepsizes. Their survey \cite{apSurvey} places these schedules in the broader context of stepsize hedging. Jeong and Hong \cite{jeongSharp} proved that these schedules attain the optimal rate up to constants among deterministic schedules fixed in advance.
Guarantees beyond a single horizon include acceleration with an unknown stopping time \cite{zhangAnytime} and, under strong convexity, a periodic Silver schedule that maintains the target accuracy after a prescribed budget \cite{choPolylog}.

\paragraph{Random stepsizes}
The empirical law of inverse Chebyshev stepsizes converges to the arcsine law \cite{apArcsine}.
Pronzato and Zhigljavsky \cite{pronzato2011} generated stepsizes with an arcsine invariant law using a dynamical system.
Kalousek \cite{kalousek2017} characterized the asymptotically optimal distribution on quadratics. Altschuler and Parrilo \cite{apArcsine} extended arcsine acceleration to smooth, strongly convex separable functions.

Allowing dependence across iterations can improve on the Silver rate in expected final objective error for smooth convex problems. Examples include sampling entire schedules in advance \cite{divilkovskiy2026}, combining random blocks \cite{grimmer2026}, and using correlated stepsizes \cite{sengupta2026}.
On quadratics, dependence can matter even when the one-step marginals agree. A random permutation of the Chebyshev steps preserves the deterministic final error because it uses each step exactly once. Uniform IID sampling from the same set leaves the counts random.

\paragraph{Frequency of large steps}
Lower bounds for predetermined schedules restrict how often large steps can occur \cite{choPolylog,jeongSharp}.
Jeong and Hong \cite{jeongSharp} count steps up to a random index in a fixed schedule.
We fix the budget and use success probabilities at individual curvatures to bound the expected count under random sampling. The IID assumption then lets us estimate the probability of missing all large steps.

\paragraph{Organization}
Section~\ref{sec:2} states the main results. Sections~\ref{sec:3} and~\ref{sec:4} prove the upper and lower bounds. Section~\ref{sec:5} presents the experiments, and Section~\ref{sec:6} concludes. The appendices contain technical proofs and experimental details.

\section{Problem formulation and main results}\label{sec:2}

\subsection{Problem formulation}\label{sec:2.1}

Consider a strongly convex quadratic function in any finite dimension.
Omitting an additive constant that does not affect the iterates, we write
\begin{equation*}
f(x)=\frac12(x-x^\star)^\top A(x-x^\star),
\qquad mI\preceq A\preceq LI,
\end{equation*}
where $A\in\mathbb R^{d\times d}$ is symmetric positive definite and $x^\star$ is the unique minimizer of $f$. For a candidate budget of $n$ steps, let $\mathcal{P}_n$ denote the distribution of the normalized stepsizes.
Gradient descent takes the form
\begin{equation}
\label{eq:update}
x_j=x_{j-1}-\frac{\alpha_j}{m}\nabla f(x_{j-1}),
\qquad \alpha_j\overset{\mathrm{iid}}{\sim}\mathcal{P}_n,
\end{equation}
where $0<m<L$, $\kappa=L/m$, and the actual stepsize is $\alpha_j/m$. We use $\lambda\in[1,\kappa]$ for an eigenvalue of $A/m$ and call it a normalized curvature.

Define the random polynomial
\begin{equation*}
P_j(\lambda)=\prod_{i=1}^{j}(1-\alpha_i\lambda).
\end{equation*}
Since the gradient is linear in the error, we have
\begin{equation}
\label{eq:error-poly}
x_j-x^\star=P_j(A/m)(x_0-x^\star).
\end{equation}
Thus, for a given stepsize sequence, the values of $P_j$ on $[1,\kappa]$ fully determine the convergence behavior of gradient descent.

For a target relative accuracy $\varepsilon\in(0,1)$ and an allowed failure probability $\delta\in(0,1)$, we retain the notation
\begin{equation*}
H=\log(1/\varepsilon),\qquad D=\log(1/\delta).
\end{equation*}
All logarithms are natural.
The main theorem assumes $H,D\ge1$, or equivalently, $\varepsilon,\delta\le e^{-1}$.

Before sampling, we fix $n$ and choose $\mathcal{P}_n$ using only $m,L,\varepsilon,\delta,n$. In particular, the distribution cannot depend on the objective, dimension, or starting point.
It may be any probability law on $\mathbb R$, with no moment restrictions, and may assign mass to zero or negative stepsizes.
Each iteration uses one exact gradient. Only the stepsizes are random.

\subsection{Three notions of high-probability iteration complexity}\label{sec:2.2}

We start with the guarantee for each fixed problem. We then restrict the test to a single curvature and finally ask one sequence to work for all curvatures and all subsequent iterations. We optimize the law separately for each requirement.

\begin{definition}[Per-instance complexity]\label{definition:instance} A budget $n$ meets the per-instance requirement if there exists a distribution $\mathcal{P}_n$ such that for every finite dimension $d$, every quadratic function $f$ satisfying the spectral bounds in Section~\ref{sec:2.1}, and every starting point $x_0$,
\begin{equation}
\label{eq:instance}
\Pr_{\mathcal{P}_n}\left\{
\|x_n-x^\star\|_2>
\varepsilon\|x_0-x^\star\|_2
\right\}\le\delta.
\end{equation}
We denote the smallest such positive integer by $N_{\mathrm{quad}}$.\end{definition}

In \eqref{eq:instance}, the failure event may depend on the problem and the starting point.
In one dimension, $n$ iterations multiply the absolute value of any nonzero initial error by $|P_n(\lambda)|$. Restricting the test to one-dimensional problems therefore gives the following weaker requirement.

\begin{definition}[Pointwise complexity]\label{definition:pointwise} A budget $n$ meets the pointwise requirement if there exists a distribution $\mathcal{P}_n$ such that
\begin{equation}
\label{eq:pointwise}
\sup_{\lambda\in[1,\kappa]}
\Pr_{\mathcal{P}_n}\left\{
|P_n(\lambda)|>\varepsilon
\right\}\le\delta.
\end{equation}
We denote the smallest such positive integer by $N_{\mathrm{pt}}$.\end{definition}

In \eqref{eq:pointwise}, we take the supremum after computing the probability for each curvature. A worst-case test may depend on $n$ and $\mathcal{P}_n$, but it must be fixed before sampling.

All directions of a given quadratic share one stepsize sequence. A direction that meets the target at step $n$ may also exceed it later. The next definition requires one event to cover all directions and all times $j\ge n$.

\begin{definition}[Uniform complexity over the spectrum]\label{definition:uniform} Suppose the stepsizes at all iterations are independent draws from the same distribution.
A budget $n$ meets the uniform requirement if there exists such a distribution $\mathcal{P}_n$ for which
\begin{equation}
\label{eq:uniform}
\Pr_{\mathcal{P}_n}\left\{
\sup_{j\ge n}\sup_{\lambda\in[1,\kappa]}
|P_j(\lambda)|>\varepsilon
\right\}\le\delta.
\end{equation}
We denote the smallest such positive integer by $N_{\mathrm{all}}$.\end{definition}

In \eqref{eq:uniform}, the entire sequence fails if the error exceeds the threshold for at least one curvature at some time $j\ge n$. Continuity of $P_j$ allows us to take the supremum over a countable dense subset of curvatures, so this event is measurable.
Table~\ref{tab:quantifiers} lists the guarantees from weakest to strongest.
We write $R_n(f,x_0)$ for the failure event in \eqref{eq:instance}.

\begin{table}[!htb]
\centering\small
\caption{Order of the quantifiers.
Each row requires a distribution $\mathcal{P}_n$ for which the indicated failure probability is at most $\delta$.}\label{tab:quantifiers}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lcccl}
\toprule
Budget & Test & Time & Failure probability & Success event \\
\midrule
$N_{\mathrm{pt}}$ & One curvature & $n$ & $\sup_\lambda \Pr\{\lvert P_n(\lambda)\rvert>\varepsilon\}$ & May vary with $\lambda$ \\
$N_{\mathrm{quad}}$ & One instance & $n$ & $\sup_{d,f,x_0}\Pr(R_n(f,x_0))$ & May vary with $f,x_0$ \\
$N_{\mathrm{all}}$ & Full spectrum & $j\ge n$ & $\Pr\{\sup_{j\ge n}\sup_{\lambda}\lvert P_j(\lambda)\rvert>\varepsilon\}$ & Shared by all \\
\bottomrule
\end{tabular}}
\end{table}

The inclusion of one-dimensional problems and the representation in \eqref{eq:error-poly} give
\begin{equation}
\label{eq:order}
N_{\mathrm{pt}}\le N_{\mathrm{quad}}\le N_{\mathrm{all}}.
\end{equation}
Indeed, for any stepsize sequence,
\begin{equation*}
\frac{\|x_n-x^\star\|_2}{\|x_0-x^\star\|_2}
\le \|P_n(A/m)\|_2
\le \sup_{\lambda\in[1,\kappa]}|P_n(\lambda)|,
\end{equation*}
whenever $x_0\ne x^\star$. Thus every distribution that satisfies the uniform requirement also satisfies the per-instance requirement.

\subsection{Finite-step complexity of the original arcsine rule}\label{sec:2.3}

First fix the arcsine distribution from the introduction.
In normalized coordinates, the inverse stepsizes $\beta_i=1/\alpha_i$ are IID with density
\begin{equation*}
\frac{1}{\pi\sqrt{(z-1)(\kappa-z)}},\qquad 1<z<\kappa.
\end{equation*}
Let $N_{\mathrm{arc,pt}}$ be the smallest positive integer for which this rule satisfies \eqref{eq:pointwise}. In contrast to $N_{\mathrm{pt}}$, here we can vary only the budget.

\begin{proposition}[Worst-case pointwise complexity of the arcsine rule]\label{proposition:arcsine} Fix $\varepsilon\in(0,1)$ and $\delta\in(0,1/2)$. Let $\Phi$ denote the standard normal distribution function.
As $\kappa\to\infty$,
\begin{equation*}
\frac{N_{\mathrm{arc,pt}}}{\kappa}
\longrightarrow
\frac{\pi^2}{4}\bigl[\Phi^{-1}(1-\delta)\bigr]^2.
\end{equation*}
At the same fixed accuracy, consider a budget that grows sublinearly in $\kappa$, with $n\to\infty$ and $n=o(\kappa)$. At the upper endpoint $\lambda=\kappa$,
\begin{equation*}
\Pr\{|P_n(\kappa)|>\varepsilon\}\longrightarrow \frac12.
\end{equation*}
\end{proposition}
\noindent\textit{Proof sketch.} Let $Y_i=\log|1-\kappa\alpha_i|$. At this endpoint, $\mathbb E Y_i\sim-2/\sqrt\kappa$ and $\operatorname{Var}(Y_i)\to\pi^2$. The ratio of the mean of the cumulative log contraction $-\sum_{i=1}^n Y_i$ to its standard deviation is therefore asymptotic to $2\sqrt{n/\kappa}/\pi$. If $n/\kappa\to u\in(0,\infty)$, the normal approximation gives a limiting failure probability of $1-\Phi(2\sqrt u/\pi)$. \hyperref[sec:D]{Appendix~D} shows that this is the largest limit over all sequences of curvatures and rules out earlier success.

Thus the linear dependence on $\kappa$ in the arcsine bound is necessary even in one dimension. We now allow the distribution to vary with the target accuracy and confidence.

\subsection{Optimal high-probability iteration complexity}\label{sec:2.4}

For brevity, write
\begin{equation*}
B(\kappa,H,D)
=\min\left\{
\kappa H,\,
\sqrt{\kappa H\max\{H,D\}}
\right\}.
\end{equation*}
\begin{theorem}[Optimal high-probability complexity of IID stepsizes]\label{theorem:iid} Suppose $\kappa\ge2$ and $H,D\ge1$. There are absolute constants $0<c<C<\infty$ such that
\begin{equation}
\label{eq:main}
cB(\kappa,H,D)
\le N_{\mathrm{pt}}
\le N_{\mathrm{quad}}
\le N_{\mathrm{all}}
\le CB(\kappa,H,D).
\end{equation}
\end{theorem}
The constants in \eqref{eq:main} are independent of the dimension, spectral bounds, accuracy, and confidence.
The three confidence regimes follow by writing $B$ as
\begin{equation*}
B(\kappa,H,D)=
\begin{cases}
\sqrt\kappa\,H, & D\le H,\\
\sqrt{\kappa HD}, & H<D<\kappa H,\\
\kappa H, & D\ge\kappa H.
\end{cases}
\end{equation*}
Section~\ref{sec:3} constructs a distribution on nonnegative stepsizes.
If $n\ge CB(\kappa,H,D)$, then with probability at least $1-\delta$, a sequence of independent draws satisfies $|P_j(\lambda)|\le\varepsilon$ simultaneously for every $\lambda\in[1,\kappa]$ and every $j\ge n$.

Section~\ref{sec:4} shows that if $n<cB(\kappa,H,D)$, then for every candidate distribution $\mathcal{P}_n$ there exists a curvature $\lambda\in[1,\kappa]$ such that
\begin{equation*}
\Pr_{\mathcal{P}_n}\{|P_n(\lambda)|>\varepsilon\}>\delta.
\end{equation*}
This curvature may depend on $n$ and $\mathcal{P}_n$ but is fixed before sampling.
The lower bound holds even when stepsizes may be negative.

Fix $H,D\ge1$ and let $\kappa\to\infty$. The original arcsine distribution needs $\Theta(\kappa)$ steps just to meet the pointwise requirement.
Theorem~\ref{theorem:iid} shows that a different distribution meets the stronger uniform requirement in $\Theta(\sqrt\kappa)$ steps.
To determine the cost of using the same distribution at every step, we next compare these budgets with those for independent draws from different laws.

\subsection{The cost of requiring a common distribution}\label{sec:2.5}

Altschuler and Parrilo \cite[Section~6]{apArcsine} ask whether relaxing the IID assumption can yield a provable gain.
To isolate the cost of a common distribution, we retain independence and allow the distribution $\mathcal{P}_{n,j}$ to vary with the iteration $j$. For a given budget $n$, the algorithm chooses the entire sequence of distributions in advance using the information allowed in Section~\ref{sec:2.1}. It cannot adapt to the iterates or to previous draws.
Since each $\mathcal{P}_{n,j}$ may be a point mass, this model includes every predetermined sequence of deterministic stepsizes.

Write $N_{\mathrm{quad}}^{\mathrm{ind}}$, $N_{\mathrm{pt}}^{\mathrm{ind}}$, and $N_{\mathrm{all}}^{\mathrm{ind}}$ for the optimal iteration counts in Definitions~\ref{definition:instance}, \ref{definition:pointwise}, and~\ref{definition:uniform} under this model.

\begin{corollary}[Cost of a common distribution]\label{corollary:independence} Under the assumptions of Theorem~\ref{theorem:iid},
\begin{equation}
\label{eq:independent}
N_{\mathrm{pt}}^{\mathrm{ind}}
\asymp N_{\mathrm{quad}}^{\mathrm{ind}}
\asymp N_{\mathrm{all}}^{\mathrm{ind}}
\asymp\sqrt\kappa H.
\end{equation}
Consequently, for every $s\in\{\mathrm{pt},\mathrm{quad},\mathrm{all}\}$,
\begin{equation}
\label{eq:cost}
\frac{N_s}{N_s^{\mathrm{ind}}}
\asymp
\min\left\{
\sqrt\kappa,\,
\sqrt{\max\{1,D/H\}}
\right\}.
\end{equation}
Here $\asymp$ means that the ratio is bounded above and below by positive constants independent of all problem parameters.
\end{corollary}

\begin{proof}
Chebyshev stepsizes control the error deterministically over the whole spectrum in $O(\sqrt\kappa H)$ iterations.
If we then use the constant normalized stepsize $2/(1+\kappa)$, the error cannot increase in any direction.
Thus
\begin{equation*}
N_{\mathrm{all}}^{\mathrm{ind}}\le C\sqrt\kappa H.
\end{equation*}
Conversely, Section~\ref{sec:4} shows that independence alone forces any sequence meeting the pointwise requirement to use at least $c\sqrt\kappa H$ iterations.
The ordering of the three complexities gives \eqref{eq:independent}, and Theorem~\ref{theorem:iid} then gives \eqref{eq:cost}.
\end{proof}

For fixed $H,D\ge1$, \eqref{eq:cost} leaves a question about constants. Can IID stepsizes match the Chebyshev budget up to a factor tending to one?
Let $N_{\mathrm{Ch}}$ be the smallest number of Chebyshev steps that reduce the relative error to $\varepsilon$ deterministically over $[1,\kappa]$.
The next result gives an exact benchmark for the per-instance and uniform requirements.

\begin{proposition}[A strict gap at fixed accuracy and confidence]\label{proposition:gap}
Fix $H>0$ and $0<\delta<1/2$, with $\varepsilon=e^{-H}$. For every $\kappa>1$,
\begin{equation*}
N_{\mathrm{quad}}^{\mathrm{ind}}=N_{\mathrm{all}}^{\mathrm{ind}}=N_{\mathrm{Ch}}.
\end{equation*}
Under IID sampling,
\begin{equation*}
\liminf_{\kappa\to\infty}
\frac{N_{\mathrm{all}}}{N_{\mathrm{Ch}}}
\ \ge\
\liminf_{\kappa\to\infty}
\frac{N_{\mathrm{quad}}}{N_{\mathrm{Ch}}}>1 .
\end{equation*}
\end{proposition}
\noindent\textit{Proof idea.}
For each budget $n$, we construct a quadratic whose normalized eigenvalues are the $n+1$ alternation points of the Chebyshev polynomial.
We choose the initial error so that the squared relative error equals the squared Chebyshev error plus a weighted sum of squared deviations from the alternating values (see \eqref{eq:alternation-error}).
If $n/N_{\mathrm{Ch}}\to1$ as $\kappa\to\infty$, the Chebyshev error tends to $\varepsilon$, while the first three weights stay bounded away from zero.
On every successful path, the error polynomial must therefore have signs $+,-,+$ at the first three points for all sufficiently large $\kappa$.

Each sign change requires an odd number of normalized stepsizes between the reciprocals of the two corresponding normalized eigenvalues.
The two open intervals are disjoint, so at least one has probability at most $1/2$ under the stepsize law.
For that interval the IID count is binomial and is odd with probability at most $1/2$, contradicting the required success probability $1-\delta>1/2$.
A random permutation of Chebyshev steps fixes both counts in advance.
The proof in \hyperref[sec:C]{Appendix~C} uses simultaneous control of several directions of one quadratic and does not establish a strict gap for $N_{\mathrm{pt}}$.

\subsection{Exact iteration count at very high confidence}\label{sec:2.6}

For $D\ge\kappa H$, Theorem~\ref{theorem:iid} gives $N_{\mathrm{quad}}=\Theta(\kappa H)$. By testing the two endpoints, we can also give a sufficient condition under which the optimal IID budget equals the best constant-stepsize budget exactly.

Let
\begin{equation*}
r=\frac{\kappa-1}{\kappa+1},
\qquad
n_0=\left\lceil
\frac{H}{\log(1/r)}
\right\rceil.
\end{equation*}
Here $r$ is the worst-case one-step contraction factor for the best constant stepsize, and $n_0$ is the smallest number of iterations it needs to reach the target.

\begin{proposition}[Exact complexity at very high confidence]\label{proposition:exact} If
\begin{equation*}
\delta<2^{-(n_0-1)},
\end{equation*}
then
\begin{equation*}
N_{\mathrm{pt}}=N_{\mathrm{quad}}=N_{\mathrm{all}}=n_0.
\end{equation*}
\end{proposition}
\begin{proof}
Fix any positive integer $n<n_0$ and any distribution $\mathcal{P}_n$ on the real line.
For $\alpha\sim\mathcal{P}_n$, the following two events cover the sample space, so at least one has probability at least $1/2$.
\begin{equation*}
\alpha\le\frac{2}{1+\kappa},
\qquad
\alpha\ge\frac{2}{1+\kappa}.
\end{equation*}
If the first event has probability at least $1/2$, take $\lambda=1$. Otherwise take $\lambda=\kappa$. On the corresponding event, the chosen endpoint satisfies
\begin{equation*}
|1-\alpha\lambda|\ge r.
\end{equation*}
By independence and the common distribution, the probability that all $n$ draws fall in the chosen event is at least $2^{-n}$. Since $r^n>\varepsilon$,
\begin{equation*}
\Pr_{\mathcal{P}_n}\{|P_n(\lambda)|>\varepsilon\}
\ge 2^{-n}
\ge 2^{-(n_0-1)}
>\delta.
\end{equation*}
Hence $N_{\mathrm{pt}}\ge n_0$. On the other hand, the constant normalized stepsize $2/(1+\kappa)$ gives $N_{\mathrm{all}}\le n_0$. The claim follows from \eqref{eq:order}.
\end{proof}

The plateau may begin before the sufficient condition in Proposition~\ref{proposition:exact} holds. We next construct an IID law for the range where acceleration is possible.

\section{Designing an order-optimal stepsize distribution}\label{sec:3}

At a budget of order $\sqrt\kappa$, the original arcsine rule fails at the upper endpoint with probability approaching $1/2$ for fixed accuracy (Proposition~\ref{proposition:arcsine}).
We address this in two stages. We cap the stepsize to limit how much one draw can amplify the error. We then change the sampling probabilities to increase mean log contraction at high curvatures while retaining enough large steps for low curvatures.
By \eqref{eq:order}, it suffices to establish the uniform guarantee \eqref{eq:uniform} in $O(B(\kappa,H,D))$ steps.

\subsection{Choosing a stepsize cap from the curvature range}\label{sec:3.1}

In an eigendirection of normalized curvature $\lambda$, a step of size $\alpha$ multiplies the error component by $1-\alpha\lambda$. Its absolute value decreases when $0<\alpha\lambda<2$ and increases when $\alpha\lambda>2$.

A simple way to prevent amplification is to restrict every stepsize to $[0,2/\kappa]$. This ensures that the error never increases in any direction.
At $\lambda=1$, however, even the largest allowed step gives a contraction factor of only $1-2/\kappa$. For large $\kappa$, this restriction forces the algorithm to take $\Omega(\kappa H)$ steps, eliminating acceleration.

We therefore allow a single step to amplify the error in some directions.
We introduce a parameter $b$ and cap the normalized stepsize at
\begin{equation}
\label{eq:cap}
0<\alpha\le\frac1b,\qquad
1\le b\le\frac{\kappa}{2}.
\end{equation}
This cap divides the spectrum into two intervals.

For low curvatures $\lambda\in[1,b)$, we have $0<\alpha\lambda<1$, so every step reduces the error.
Using $1-x\le e^{-x}$, we obtain, for every $j\ge n$,
\begin{equation}
\label{eq:low-sum}
|P_j(\lambda)|
\le\exp\left(-\lambda\sum_{i=1}^{j}\alpha_i\right)
\le\exp\left(-\sum_{i=1}^{n}\alpha_i\right).
\end{equation}
Thus, if the first $n$ stepsizes sum to at least $H$, the error meets the target throughout the low-curvature interval from step $n$ onward.

For the remaining curvatures $\lambda\in[b,\kappa]$, the cap alone generally cannot ensure contraction at every step.
Within the range in \eqref{eq:cap}, we now restrict $\alpha$ to $[1/\kappa,1/b]$ and set
\begin{equation*}
K=\frac{\kappa}{b},\qquad
\ell=\frac{\lambda}{b},\qquad
\alpha=\frac1{bZ},
\end{equation*}
where $Z$ takes values in $[1,K]$. Then
\begin{equation}
\label{eq:rescale}
1-\alpha\lambda=1-\frac{\ell}{Z},
\qquad \ell\in[1,K].
\end{equation}
Designing stepsizes for $[b,\kappa]$ now amounts to choosing a distribution for $Z$ on $[1,K]$. Increasing $b$ reduces $K$ but also limits how much each step can contribute to the sum in \eqref{eq:low-sum}. We first design the distribution for fixed $b$ and then choose $b$ to meet the convergence requirements on both intervals.

\subsection{Reweighting the arcsine law at high curvatures}\label{sec:3.2}

In view of \eqref{eq:rescale}, a natural choice for $Z$ is the arcsine law on $[1,K]$,
\begin{equation}
\label{eq:arcsine}
\omega_K(dz)=
\frac{dz}{\pi\sqrt{(z-1)(K-z)}},
\qquad 1<z<K.
\end{equation}
This choice has two useful properties.
First, integration against the arcsine density gives
\begin{equation*}
\mathbb E_{\omega_K}\frac1Z=\frac1{\sqrt K},
\end{equation*}
so the mean normalized stepsize is
\begin{equation*}
\mathbb E\alpha
=\frac1{b\sqrt K}
=\frac1{\sqrt{\kappa b}}.
\end{equation*}
When $b$ is small, the algorithm can still make rapid progress in directions of low curvature.

Second, the arcsine law gives the same mean log contraction in every direction in the high-curvature interval.
More precisely, let the one-step change in log error be
\begin{equation*}
Y_\ell=\log\left|1-\frac{\ell}{Z}\right|.
\end{equation*}
Then, for every $\ell\in[1,K]$,
\begin{equation}
\label{eq:mean}
\mathbb E_{\omega_K}Y_\ell
=\log\frac{\sqrt K-1}{\sqrt K+1}
\sim-\frac2{\sqrt K}.
\end{equation}
The fluctuations, however, vary across directions.
The calculation in \hyperref[sec:A]{Appendix~A} gives
\begin{equation}
\label{eq:second-moment}
\mathbb E_{\omega_K}Y_\ell^2
\le C\sqrt{\frac{\ell}{K}}.
\end{equation}
As $K\to\infty$, the variance tends to zero at $\ell=1$ but to $\pi^2$ at $\ell=K$ (Appendices~\hyperref[sec:A]{A} and~\hyperref[sec:D]{D}).
As long as the effective condition number $K$ remains large, changing $b$ alone leaves us with the difficulty identified in Proposition~\ref{proposition:arcsine}, now on the rescaled interval.

Write $-\mathbb E Y_\ell$ for the mean log contraction.
To reduce the failure probability at high curvatures, we seek a lower bound on this mean that grows with curvature while keeping the second-moment bound in \eqref{eq:second-moment} of the same order.
The cumulative contraction can then outgrow the fluctuations sooner, even if the variance of a single step changes little.
Section~\ref{sec:5.3} examines the mean and standard deviation separately.

How can one distribution achieve this across curvatures? With the convention $\log 0=-\infty$, the definition of $Y_\ell$ gives
\begin{equation}
\label{eq:signs}
\begin{cases}
Y_\ell>0, & Z<\ell/2,\\
Y_\ell=0, & Z=\ell/2,\\
Y_\ell<0, & Z>\ell/2.
\end{cases}
\end{equation}
For fixed $\ell$, smaller values of $Z$ correspond to larger steps.
These steps amplify the error when $Z<\ell/2$. An increasing weight reduces their sampling probability relative to steps that contract the error.
At the same time, \eqref{eq:low-sum} requires the stepsizes to add up to a sufficiently large value at low curvatures.
We therefore keep the weight bounded below by a positive constant.

Consider a family of weights with both properties.
For $\gamma>0$, let
\begin{equation*}
w_\gamma(z)=1-\frac{1}{2z^\gamma},\qquad
\nu_{K,\gamma}(dz)=
\frac{w_\gamma(z)\,\omega_K(dz)}
     {\mathbb E_{\omega_K}w_\gamma(Z)}.
\end{equation*}
On $1\le z\le K$, we have $1/2\le w_\gamma(z)\le1$. The mean stepsize after reweighting is still $\Theta(1/\sqrt{\kappa b})$, and the constant in \eqref{eq:second-moment} increases by at most a factor of two.

To quantify the effect of reweighting, fix $0<\gamma<1/2$ and compare each weight with $w_*=w_\gamma(\ell/2)$, using the same formula even if $\ell/2<1$.
Before normalization, the mean log contraction satisfies
\begin{equation}
\label{eq:weight-split}
-\mathbb E_{\omega_K}[w_\gamma(Z)Y_\ell]
=w_*(-\mathbb E_{\omega_K}Y_\ell)
+\mathbb E_{\omega_K}[(w_*-w_\gamma(Z))Y_\ell].
\end{equation}
The second term is nonnegative by \eqref{eq:signs}. Relative to $w_*$, the weight is smaller on draws that amplify the error and larger on draws that reduce it.

For $\ell\ge8$, consider just the amplifying draws with $Z\in[\ell/8,\ell/4]$.
This interval has probability at least $c\sqrt{\ell/K}$ under $\omega_K$. There $Y_\ell\ge\log3$ and $w_*-w_\gamma(Z)\ge c_\gamma\ell^{-\gamma}$.
Reducing the weight of these draws alone contributes at least $c'_\gamma\ell^{1/2-\gamma}/\sqrt K$ to the second term.
For $\ell<8$, the first term already has the required order by \eqref{eq:mean}.
After normalization, \hyperref[sec:A]{Appendix~A} gives
\begin{equation*}
-\mathbb E_{\nu_{K,\gamma}}Y_\ell
\ge c_\gamma\frac{\ell^{1/2-\gamma}}{\sqrt K},
\qquad
\mathbb E_{\nu_{K,\gamma}}Y_\ell^2
\le C\sqrt{\frac{\ell}{K}} .
\end{equation*}

Section~\ref{sec:3.3} combines tail bounds over a grid whose size grows with the iteration count. We therefore want the tail probability to decrease faster at larger $\ell$.
With $s=a\ell^{-\gamma}$, the bounds on the linear term and the quadratic remainder in the exponential moment involve the same power of $\ell$. Specifically,
\begin{equation*}
\mathbb E_{\nu_{K,\gamma}} e^{sY_\ell}
\le 1-\bigl(c_\gamma a-C_\gamma a^2\bigr)
\frac{\ell^{1/2-2\gamma}}{\sqrt K},\qquad 0<a\le1.
\end{equation*}
The coefficient is positive for small $a$, and the exponent of $\ell$ is positive for $\gamma<1/4$.
We take $\gamma=1/8$ and write $w=w_{1/8}$ and $\nu_K=\nu_{K,1/8}$. This gives the sampling rule
\begin{equation}
\label{eq:weighted}
\begin{aligned}
\alpha&=\frac1{bZ},\qquad Z\sim\nu_K,\\
\nu_K(dz)&=
\frac{w(z)\omega_K(dz)}
{\mathbb E_{\omega_K}w(Z)},\\
w(z)&=1-\frac1{2z^{1/8}},
\qquad K=\frac{\kappa}{b}.
\end{aligned}
\end{equation}
The following one-step estimate will be used throughout the proof.

\begin{lemma}[One-step contraction under the weighted arcsine law]\label{lemma:moment} There are absolute constants $a,c>0$ such that for every $K\ge2$ and $\ell\in[1,K]$, setting $s=a\ell^{-1/8}$ gives
\begin{equation}
\label{eq:moment}
\mathbb E_{\nu_K}
\left|1-\frac{\ell}{Z}\right|^s
\le
\exp\left(-\frac{c\ell^{1/4}}{\sqrt K}\right).
\end{equation}
\end{lemma}
\hyperref[sec:A]{Appendix~A} gives the integral estimates and the exponential moment expansion.
Lemma~\ref{lemma:moment} allows the analysis to use a different $s$ for each curvature.
The algorithm uses the same distribution $\nu_K$ for all directions and requires no individual eigenvalues.

\subsection{Uniform convergence over the spectrum}\label{sec:3.3}

We bound the number of steps needed on each curvature interval separately.
Below, $c,C$ denote positive constants independent of the problem parameters.
Their values may change from line to line.

\subsubsection{Low curvatures}\label{sec:3.3.1}

By \eqref{eq:low-sum}, it suffices to show that the sum of the stepsizes reaches $H$ with sufficiently high probability.
Since $1/2\le w(z)\le1$, we have
\begin{equation*}
\mathbb E_{\nu_K}\frac1Z
=
\frac{\mathbb E_{\omega_K}[w(Z)/Z]}
{\mathbb E_{\omega_K}w(Z)}
\ge\frac1{2\sqrt K}.
\end{equation*}
Let $Z_1,\ldots,Z_n$ be independent draws from $\nu_K$. For $n\ge4bH\sqrt K$,
\begin{equation*}
\mathbb E\sum_{i=1}^n\frac1{Z_i}
\ge\frac{n}{2\sqrt K}
\ge2bH.
\end{equation*}
Since $Z_i^{-1}\in[0,1]$, the multiplicative Chernoff bound \cite[Theorem~1.10.5]{doerr2020} gives
\begin{equation*}
\Pr\left\{
\sum_{i=1}^n\frac1{Z_i}<bH
\right\}
\le\exp\left(-\frac{n}{16\sqrt K}\right).
\end{equation*}
Combining this with \eqref{eq:low-sum}, we obtain, for $b>1$,
\begin{equation}
\label{eq:low}
\Pr\left\{
\sup_{j\ge n}\sup_{1\le\lambda<b}
|P_j(\lambda)|>\varepsilon
\right\}
\le\exp\left(-\frac{n}{16\sqrt K}\right).
\end{equation}
When $b=1$, the low-curvature interval is empty.

\subsubsection{High curvatures}\label{sec:3.3.2}

In view of \eqref{eq:rescale}, write
\begin{equation*}
F_j(\ell)=\prod_{i=1}^j
\left(1-\frac{\ell}{Z_i}\right),
\qquad 1\le\ell\le K.
\end{equation*}
First fix $\ell$. By Lemma~\ref{lemma:moment} and independence, taking $s=a\ell^{-1/8}$ gives
\begin{equation*}
\mathbb E|F_n(\ell)|^s
\le\exp\left(-\frac{cn\ell^{1/4}}{\sqrt K}\right).
\end{equation*}
Moreover, $\{|F_j(\ell)|^s\}_{j\ge0}$ is a nonnegative supermartingale.
For any $h>0$, Ville's maximal inequality \cite[Lemma~1]{howard2020} therefore gives
\begin{equation}
\label{eq:high-point}
\begin{aligned}
\Pr\left\{\sup_{j\ge n}|F_j(\ell)|>e^{-h}\right\}
&\le e^{sh}\mathbb E|F_n(\ell)|^s\\
&\le\exp\left(
ah-\frac{cn\ell^{1/4}}{\sqrt K}
\right).
\end{aligned}
\end{equation}
The last step in \eqref{eq:high-point} uses $\ell\ge1$, so $e^{sh}=e^{ah\ell^{-1/8}}\le e^{ah}$.

For fixed $\ell$, \eqref{eq:high-point} already covers all $j\ge n$. To pass to the continuous spectrum, we also need a finite grid that controls the maximum of the polynomial over the interval.
The required grid density grows with the degree $j$. We therefore group the iterations into blocks $N\le j<2N$, where $N=2^v n$ and $v=0,1,\ldots$. Within each block, all degrees are bounded by $2N$, so one grid suffices.

Using the bound at $\ell=1$ everywhere would cost an extra logarithmic factor. The $\ell^{1/4}$ term in \eqref{eq:high-point} makes the grid bounds summable.

\begin{lemma}[Uniform convergence at high curvatures]\label{lemma:uniform} There are absolute constants $a,c,C>0$ such that for $n\ge\sqrt K$,
\begin{equation}
\label{eq:high}
\Pr\left\{
\sup_{j\ge n}\sup_{1\le\ell\le K}
|F_j(\ell)|>e^{-H}
\right\}
\le C\exp\left(aH-\frac{cn}{\sqrt K}\right).
\end{equation}
\end{lemma}
\begin{proof}
Fix a block $N\le j<2N$ as above.
Change variables by setting
\begin{equation*}
\ell(\theta)=1+(K-1)\sin^2\frac{\theta}{2},
\qquad \theta\in[0,\pi],
\end{equation*}
and write $G_j(\theta)=F_j(\ell(\theta))$. Since $G_j$ is an even trigonometric polynomial of degree at most $2N$, Bernstein's inequality \cite{kalmykov2021} gives
\begin{equation*}
\|G_j'\|_\infty\le2N\|G_j\|_\infty.
\end{equation*}
Choose the equally spaced grid on $[0,\pi]$ given by
\begin{equation*}
\theta_k=\frac{k\pi}{8N},
\qquad k=0,1,\ldots,8N.
\end{equation*}
Every point lies within $\pi/(16N)$ of a grid point. The resulting error is at most $(\pi/8)\|G_j\|_\infty$, so
\begin{equation}
\label{eq:grid}
\|G_j\|_\infty
\le2\max_{0\le k\le8N}|G_j(\theta_k)|.
\end{equation}
Let $u=N/\sqrt K\ge1$. By construction,
\begin{equation*}
\ell(\theta_k)\ge1+c\frac{k^2}{u^2},
\end{equation*}
which implies
\begin{equation}
\label{eq:grid-decay}
u\ell(\theta_k)^{1/4}
\ge c'\left(u+\sqrt{uk}\right).
\end{equation}
Apply \eqref{eq:high-point} at each grid point with $N$ in place of $n$ and $h=H+\log2$. Combining \eqref{eq:grid} and \eqref{eq:grid-decay} gives
\begin{equation*}
\begin{aligned}
&\Pr\left\{
\sup_{N\le j<2N}
\sup_{1\le\ell\le K}
|F_j(\ell)|>e^{-H}
\right\}\\
&\quad\le
C e^{aH-cu}
\sum_{k=0}^{8N}e^{-c\sqrt{uk}}\\
&\quad\le C'e^{aH-cu},
\end{aligned}
\end{equation*}
where the last step uses $u\ge1$ and the convergence of $\sum_{k\ge0}e^{-c\sqrt{k}}$.

Finally, sum over $N=2^v n$. Since $n/\sqrt K\ge1$ and $2^v\ge v+1$, we have $\sum_{v\ge0}e^{-c2^v n/\sqrt K}\le e^{-cn/\sqrt K}/(1-e^{-c})$. This proves \eqref{eq:high}.
\end{proof}

\subsection{Choosing the cap for a given accuracy and confidence}\label{sec:3.4}

We now combine the guarantees for the two intervals.
By \eqref{eq:low} and \eqref{eq:high}, a sufficient condition for each failure probability to be at most $\delta/2$ is
\begin{equation*}
n\ge C\sqrt K(bH+D).
\end{equation*}
Substituting $K=\kappa/b$ gives
\begin{equation}
\label{eq:sufficient}
n\ge C\left(
H\sqrt{\kappa b}
+D\sqrt{\frac{\kappa}{b}}
\right).
\end{equation}
The two terms in \eqref{eq:sufficient} respond to $b$ in opposite ways.
Under our distribution, the mean stepsize is $\Theta(1/\sqrt{\kappa b})$. The accuracy term $H\sqrt{\kappa b}$ therefore grows with $b$ because steps at low curvatures must add up to enough contraction.
Meanwhile, the scale $\sqrt K=\sqrt{\kappa/b}$ governing the tail bounds in \eqref{eq:low} and \eqref{eq:high} decreases.
This reduces the confidence term $D\sqrt{\kappa/b}$. We can thus choose $b$ according to $D/H$.

When $D\le H$, take $b=1$. No further cap is needed, and \eqref{eq:sufficient} gives
\begin{equation*}
n=O(\sqrt\kappa H).
\end{equation*}
When $H<D\le\kappa H/2$, take $b=D/H$ to balance the two terms in \eqref{eq:sufficient}. This gives
\begin{equation*}
n=O(\sqrt{\kappa HD}).
\end{equation*}
When $D>\kappa H/2$, balancing the terms would require a value of $b$ outside the range in \eqref{eq:cap}. We switch to the constant normalized stepsize $2/(1+\kappa)$. By Section~\ref{sec:2.6}, this rule meets the uniform requirement deterministically after
\begin{equation*}
n_0=\left\lceil\frac{H}{\log((\kappa+1)/(\kappa-1))}\right\rceil=O(\kappa H)
\end{equation*}
steps.
Since $B(\kappa,H,D)\ge\kappa H/\sqrt2$ in this case, we still have $n_0=O(B(\kappa,H,D))$.

Combining the three cases gives
\begin{equation*}
N_{\mathrm{all}}\le C B(\kappa,H,D),
\end{equation*}
which proves the upper bound in Theorem~\ref{theorem:iid}. The switch at $D>\kappa H/2$ guarantees that the constant stepsize attains the optimal order.
Proposition~\ref{proposition:exact} gives a separate sufficient condition for exact optimality.

\subsection{Sampling the stepsizes}\label{sec:3.5}

Algorithm~\ref{alg:weighted} samples from \eqref{eq:weighted} by accepting a proposal $Z$ from the original arcsine law with probability $w(Z)$.

\begin{figure}[!htb]\hrule\medskip\small

\refstepcounter{algorithm}\label{alg:weighted}%
\textbf{Algorithm \thealgorithm. Gradient descent with IID weighted arcsine stepsizes}\par\medskip

\textbf{Input.} Spectral bounds $m,L$, relative accuracy $\varepsilon$, allowed failure probability $\delta$, initial point $x_0$, and iteration budget $n$.

\textbf{Initialization.} Compute
\begin{equation*}
\kappa=\frac Lm,\qquad
H=\log\frac1\varepsilon,\qquad
D=\log\frac1\delta,\qquad
b=\max\left\{1,\frac DH\right\}.
\end{equation*}
For $\kappa\ge2$, the condition $D>\kappa H/2$ is equivalent to $b>\kappa/2$. For $j=1,\ldots,n$, perform the following steps.

\begin{enumerate}
\item If $b>\kappa/2$, set $\alpha_j=2/(1+\kappa)$ and go to step 3.
\item If $b\le\kappa/2$, let $K=\kappa/b$. Independently draw $\vartheta\sim\operatorname{Unif}[0,\pi]$ and $U\sim\operatorname{Unif}[0,1]$. Set $Z=1+(K-1)\sin^2(\vartheta/2)$. If $U>w(Z)$, draw both variables independently again and repeat until acceptance.
Set $\alpha_j=1/(bZ)$.
\item Update $x_j=x_{j-1}-(\alpha_j/m)\nabla f(x_{j-1})$ as in \eqref{eq:update}.
\end{enumerate}

\textbf{Output.} The iterate $x_n$.

\medskip\hrule\end{figure}

Algorithm~\ref{alg:weighted} chooses $\mathcal{P}_n$ using only the spectral bounds, accuracy, and confidence.
If the run continues, each new step uses an independent draw under the same rule.

\begin{samepage}
Since each proposal is accepted with probability $w(Z)\ge1/2$, each accepted stepsize takes at most two proposals on average.
Rejection sampling requires no function or gradient evaluations, so each iteration still uses just one exact gradient.
\end{samepage}

\section{Lower bound on the optimal iteration count}\label{sec:4}

By \eqref{eq:order}, it suffices to show that the pointwise guarantee \eqref{eq:pointwise} implies $n\ge cB(\kappa,H,D)$.
Throughout this section, $\kappa\ge2$ and $H,D\ge1$. We fix the budget $n$ and the candidate distribution $\mathcal{P}_n$ before choosing any test curvature. All tests are fixed before sampling.

\subsection{Outline of the proof}\label{sec:4.1}

Section~\ref{sec:3} imposed a cap $1/b$ on the stepsize. For an arbitrary law, we instead choose a threshold $1/t$ and call step $i$ large if $\alpha_i\ge1/t$, where $1\le t\le\kappa$.
The threshold is a tool for analyzing the law and imposes no restriction on its support.

A large step can reduce the error quickly at curvature $1$ but amplify it at higher curvatures.
We use the pointwise guarantee at high curvatures to limit the expected number of large steps. We cannot limit their number on every successful path, since different curvatures may have different failure events.
Applying the same bound across thresholds also limits the total contribution of the smaller steps.

There are then two ways to meet the target at curvature $1$. Either the budget is large enough for the small steps alone to provide the required contraction, or the algorithm has to draw often enough to make missing all large steps unlikely.
This is why our lower bound involves the smaller of two terms, while the sufficient budget in \eqref{eq:sufficient} involves their sum.
We will choose $t$ to balance the two terms whenever the parameter range permits.

The frequency bound and the basic accuracy bound in Sections~\ref{sec:4.2} and~\ref{sec:4.3} use only independence.
The common law enters in Section~\ref{sec:4.4}, where we estimate the probability of missing all large steps.

\subsection{How often can large steps occur?}\label{sec:4.2}

We allow the independent stepsizes to have different distributions in this subsection and the next.
For the lower bound, we may restrict every stepsize to $[1/\kappa,1]$. Let $\widehat\alpha$ be the projection of a real number $\alpha$ onto this interval.
Since $1/\lambda\in[1/\kappa,1]$ for every $\lambda\in[1,\kappa]$, we have
\begin{equation*}
|1-\widehat\alpha\lambda|
=\lambda\left|\widehat\alpha-\frac1\lambda\right|
\le\lambda\left|\alpha-\frac1\lambda\right|
=|1-\alpha\lambda|.
\end{equation*}
Projecting the draws separately preserves independence. If the original draws are IID, so are their projections. It cannot increase the error at any curvature, so the projected stepsizes inherit the pointwise guarantee. We continue to denote them by $\alpha_i$.
For $t\in[1,\kappa]$, define
\begin{equation*}
M(t)=\sum_{i=1}^{n}
\Pr\left\{\alpha_i\ge\frac1t\right\}.
\end{equation*}
Here $M(t)$ is the expected number of large steps among the first $n$ iterations.

Counting large steps alone misses the cumulative effect of the other steps.
To include this effect, define
\begin{equation}
\label{eq:truncated}
\begin{aligned}
Q(t)
&=\sum_{i=1}^{n}
\mathbb E\min\{1,t\alpha_i\}\\
&=M(t)+t\sum_{i=1}^{n}
\mathbb E\left[
\alpha_i\mathbf 1_{\{\alpha_i<1/t\}}
\right].
\end{aligned}
\end{equation}
In $Q(t)$, each large step contributes one, and each small step contributes its size relative to the threshold.
Extend $M(s)$ by setting $M(s)=n$ for $s>\kappa$. Integrating the indicators of $\alpha_i\ge1/s$ term by term gives
\begin{equation}
\label{eq:tail-count}
Q(t)=t\int_t^\infty \frac{M(s)}{s^2}\,ds.
\end{equation}
Thus a bound on $M$ across thresholds also controls the contribution of small steps.

\begin{lemma}[Frequency of large steps]\label{lemma:frequency} Let $\alpha_1,\ldots,\alpha_n$ be independent random stepsizes in $[1/\kappa,1]$ that satisfy the pointwise guarantee
\begin{equation*}
\sup_{1\le\lambda\le\kappa}
\Pr\left\{
\left|\prod_{i=1}^{n}(1-\alpha_i\lambda)\right|
>\varepsilon
\right\}\le\delta.
\end{equation*}
If $\delta\le e^{-1}$, there is an absolute constant $C>0$ such that for every $1\le t\le\kappa$,
\begin{equation}
\label{eq:frequency}
M(t)\le Q(t)
\le C\left(1+n\sqrt{\frac{t}{\kappa}}\right).
\end{equation}
\end{lemma}
\noindent\textit{Proof sketch.} First suppose $t\le\kappa/8$. Each large step $\alpha_i\ge1/t$ gives $|1-\alpha_i\lambda|\ge3$ for $\lambda\ge4t$. Testing just one high curvature cannot effectively limit the number of large steps.
A single stepsize close to $1/\lambda$ can offset the preceding amplification.

To limit this compensation, we average over test curvatures in $[2t,\kappa]$ such that $1/\lambda$ follows the arcsine law on $[1/\kappa,1/(2t)]$. A large step never reduces the error on this test interval.
On a subinterval whose probability is bounded below by a positive constant, it amplifies the error by a factor of at least three.
In contrast, the mean log contraction supplied by any small step under this curvature distribution is at most $C\sqrt{t/\kappa}$.

Pointwise success allows some paths to fail, so the expected cumulative log error could still be positive.
We truncate the positive log increments from large steps. The truncated sum is negative on every successful path and has finite variance for almost every curvature under the test distribution. If the mean is positive, the sum falls below it by at least that amount with probability at least $1-\delta$. This bounds the mean by a constant times the standard deviation.

To compare the two bounds, let $B_*$ be the largest ratio of $M(t)$ to $1+n\sqrt{t/\kappa}$ over all thresholds.
After averaging over curvatures and dividing by $1+n\sqrt{t/\kappa}$, the contribution of large steps grows linearly with this ratio. Independence and a second-moment estimate bound the normalized contribution of the standard deviation by $C\sqrt{B_*}$.
Taking the supremum gives $B_*\le C+C\sqrt{B_*}$, so $B_*$ is bounded.
\hyperref[sec:B]{Appendix~B} gives the details, including the passage from $M$ to $Q$ via \eqref{eq:tail-count}. For $t>\kappa/8$, $Q(t)\le n$ suffices.

For example, if $n\asymp\sqrt\kappa$, the expected number of steps above any fixed positive threshold is only $O(1)$ over the entire run.
We next determine how many steps are needed to reach the target accuracy under this constraint.

\subsection{A basic lower bound for the target accuracy}\label{sec:4.3}

Before analyzing the probability of missing large steps, we show that the pointwise guarantee requires $\Omega(\sqrt\kappa H)$ iterations even if the steps have different distributions.

For any fixed $\lambda$, success at step $n$ implies
\begin{equation*}
\sum_{i=1}^{n}
\log|1-\alpha_i\lambda|
\le-H.
\end{equation*}
Keeping only the steps that reduce the error still gives a total log contraction of at least $H$. Write $g(u)=\max\{-\log|1-u|,0\}$ and set $g(1)=+\infty$. Since the probability of success is at least $1-\delta$,
\begin{equation}
\label{eq:progress}
\sum_{i=1}^n\mathbb E\,g(\alpha_i\lambda)
\ge(1-\delta)H.
\end{equation}
Integrate \eqref{eq:progress} over $[1,t]$ against $d\lambda/\lambda$. For any $\alpha>0$,
\begin{equation*}
\int_1^t g(\alpha\lambda)\frac{d\lambda}{\lambda}
=\int_\alpha^{t\alpha}g(u)\frac{du}{u}
\le C\min\{1,t\alpha\}.
\end{equation*}
Indeed, $g(u)/u$ is bounded near zero, has only an integrable logarithmic singularity at $u=1$, and vanishes for $u\ge2$. Nonnegativity allows us to interchange expectation and integration even when the stepsize distributions have atoms.

Combining this estimate with Lemma~\ref{lemma:frequency} gives
\begin{equation}
\label{eq:integral}
\begin{aligned}
(1-\delta)H\log t
&\le CQ(t)\\
&\le C'\left(1+n\sqrt{\frac t\kappa}\right).
\end{aligned}
\end{equation}
Fix a sufficiently large absolute constant $t_0$ such that $(1-e^{-1})\log t_0\ge2C'$. For $\kappa\ge t_0$, take $t=t_0$ in \eqref{eq:integral}. Using $H,D\ge1$ and rearranging gives
\begin{equation}
\label{eq:basic}
n\ge c\sqrt\kappa H.
\end{equation}
For $2\le\kappa<t_0$, take $t=2$ in the first inequality of \eqref{eq:integral} and use $Q(2)\le n$. Adjusting the absolute constant gives \eqref{eq:basic} in this case as well.

So far, we have used only independence.
Thus \eqref{eq:basic} also gives the pointwise lower bound needed for Corollary~\ref{corollary:independence}.

Equation \eqref{eq:basic} simplifies the frequency bound.
Since $H\ge1$, we can absorb the constant term in \eqref{eq:frequency} into the second term.
For all $t\in[1,\kappa]$,
\begin{equation}
\label{eq:simple-frequency}
M(t)\le Q(t)\le Cn\sqrt{\frac t\kappa}.
\end{equation}

\subsection{The confidence cost of missing large steps}\label{sec:4.4}

We now return to the IID model.
Let $\widehat{\mathcal{P}}_n$ be the distribution obtained by applying the projection in Section~\ref{sec:4.2} to $\mathcal{P}_n$. We first use \eqref{eq:simple-frequency} to estimate the probability of missing all large steps in $n$ draws.
We then bound the cumulative contraction at $\lambda=1$ on this event.
The resulting budget constraints correspond to the confidence and accuracy terms in \eqref{eq:sufficient}, respectively.

\subsubsection{Probability of missing all large steps}\label{sec:4.4.1}

Write the probability of a large step on a single draw as
\begin{equation*}
p_t=\Pr_{\widehat{\mathcal{P}}_n}\left\{\alpha\ge\frac1t\right\}.
\end{equation*}
The common distribution and \eqref{eq:simple-frequency} give
\begin{equation}
\label{eq:one-draw}
p_t=\frac{M(t)}n
\le C\sqrt{\frac t\kappa}.
\end{equation}
Fix an absolute constant $0<\rho\le1/2$ small enough that $C\sqrt\rho\le1/2$ for the constant in \eqref{eq:one-draw}. Then $p_t\le1/2$ for $2\le t\le\rho\kappa$. Let $E_t$ be the event that no large step occurs,
\begin{equation*}
E_t=
\left\{
\alpha_i<\frac1t,\quad i=1,\ldots,n
\right\}.
\end{equation*}
Since the draws are IID and $\log(1-x)\ge-2x$ on $[0,1/2]$, we obtain
\begin{equation}
\label{eq:miss}
\begin{aligned}
\Pr(E_t)
&=(1-p_t)^n\\
&\ge\exp(-2np_t)\\
&\ge\exp\left(-Cn\sqrt{\frac t\kappa}\right).
\end{aligned}
\end{equation}
Equation \eqref{eq:one-draw} is where the common distribution first matters.
It converts the expected count $M(t)$ into the same probability $p_t$ at every step.
Independence then gives the product in \eqref{eq:miss}. With different distributions, even $M(t)=1$ would allow one step to be large with certainty and every other step to be small.
The probability of missing all large steps would then be zero.

\subsubsection{How much contraction can small steps provide on their own?}\label{sec:4.4.2}

A lower bound on the probability of $E_t$ alone is insufficient.
If small steps can already achieve the target on this event, missing large steps need not cause failure.

Fix $\lambda=1$ and denote the cumulative log contraction in the first $n$ steps by
\begin{equation*}
S_n=-\log|P_n(1)|.
\end{equation*}
On $E_t$, every stepsize satisfies $0<\alpha_i<1/t\le1/2$. Hence
\begin{equation}
\label{eq:small-sum}
0\le S_n
=\sum_{i=1}^n-\log(1-\alpha_i)
\le2\sum_{i=1}^n\alpha_i.
\end{equation}
The event $E_t$ imposes the same separate restriction $\alpha_i<1/t$ on each draw.
Conditional on $E_t$, the stepsizes thus remain IID with the projected law conditioned on $[1/\kappa,1/t)$. The conditional mean of their sum is $n$ times the conditional mean of one draw.
For $\alpha\sim\widehat{\mathcal{P}}_n$, \eqref{eq:truncated} gives
\begin{equation*}
Q(t)=n\mathbb E\min\{1,t\alpha\}
=M(t)+nt\,\mathbb E[\alpha\mathbf 1_{\{\alpha<1/t\}}].
\end{equation*}
Taking conditional expectations in \eqref{eq:small-sum} and using this identity yields
\begin{equation*}
\begin{aligned}
\mathbb E[S_n\mid E_t]
&\le 2n\,\mathbb E[\alpha\mid\alpha<1/t]\\
&=\frac{2[Q(t)-M(t)]}{t(1-p_t)}\\
&\le\frac{4Q(t)}t
\le C\frac n{\sqrt{\kappa t}}.
\end{aligned}
\end{equation*}
The penultimate bound uses $M(t)\ge0$ and $p_t\le1/2$. The last bound follows from \eqref{eq:simple-frequency}.

Suppose the iteration count satisfies
\begin{equation}
\label{eq:short}
n<c_1H\sqrt{\kappa t}.
\end{equation}
Choosing the absolute constant $c_1>0$ sufficiently small ensures that
\begin{equation*}
\mathbb E[S_n\mid E_t]\le\frac H2.
\end{equation*}
Applying Markov's inequality to the nonnegative variable $S_n$ under the conditional distribution gives
\begin{equation*}
\Pr\{S_n\ge H\mid E_t\}
\le\frac{\mathbb E[S_n\mid E_t]}H
\le\frac12.
\end{equation*}
Thus, under \eqref{eq:short}, if no large step occurs, the conditional probability that the small steps fail to achieve the target is at least $1/2$.

\subsubsection{From failure probability to a lower bound on the budget}\label{sec:4.4.3}

Combining \eqref{eq:miss} with this conditional failure probability gives
\begin{equation}
\label{eq:failure}
\begin{aligned}
\Pr\{|P_n(1)|>\varepsilon\}
&\ge\Pr(E_t)\Pr\{S_n<H\mid E_t\}\\
&\ge\frac12
\exp\left(-Cn\sqrt{\frac t\kappa}\right).
\end{aligned}
\end{equation}
By the pointwise requirement \eqref{eq:pointwise}, the lower bound in \eqref{eq:failure} cannot exceed $\delta$. Hence
\begin{equation*}
D\le\log2+Cn\sqrt{\frac t\kappa}.
\end{equation*}
Since $D\ge1$, we have $D-\log2\ge(1-\log2)D$, and therefore
\begin{equation}
\label{eq:confidence}
n\ge c_2D\sqrt{\frac\kappa t}.
\end{equation}
Thus \eqref{eq:confidence} is necessary whenever \eqref{eq:short} holds. Otherwise $n\ge c_1H\sqrt{\kappa t}$. These alternatives give the following bound.

\begin{lemma}[Lower bound from missing large steps]\label{lemma:missing} Under the assumptions of Theorem~\ref{theorem:iid}, there are absolute constants $c>0$ and $0<\rho\le1/2$ with the following property. Suppose $\alpha_1,\ldots,\alpha_n$ are IID draws from a distribution $\mathcal{P}_n$ and satisfy the pointwise guarantee. Then for every $2\le t\le\rho\kappa$,
\begin{equation}
\label{eq:necessary}
n\ge c\min\left\{
H\sqrt{\kappa t},\,
D\sqrt{\frac\kappa t}
\right\}.
\end{equation}
\end{lemma}
The minimum in \eqref{eq:necessary} reflects the two ways to meet the target. The small steps can supply enough contraction on their own, or the budget must make missing all large steps sufficiently unlikely. The projection in Section~\ref{sec:4.2} extends this bound to every law on the real line.

\subsection{Matching lower bound}\label{sec:4.5}

We now combine \eqref{eq:basic} and Lemma~\ref{lemma:missing} to complete the lower bound in Theorem~\ref{theorem:iid}.

If $D\le2H$, then
\begin{equation*}
B(\kappa,H,D)\le\sqrt{2\kappa}\,H,
\end{equation*}
so \eqref{eq:basic} suffices.
If $\rho\kappa<2$, an absolute constant bounds $\kappa$ from above, and \eqref{eq:basic} again suffices.

It remains to consider $D>2H$ and $\rho\kappa\ge2$. Since \eqref{eq:necessary} holds for every admissible $t$, we can choose the threshold that maximizes the lower bound.
The first term increases with $t$, the second decreases, and they agree at $t=D/H$. We therefore choose
\begin{equation}
\label{eq:threshold}
t=\min\left\{\frac DH,\rho\kappa\right\}.
\end{equation}
Substituting into \eqref{eq:necessary} yields
\begin{equation*}
\begin{aligned}
n
&\ge cH\sqrt{\kappa t}\\
&=c\min\left\{
\sqrt{\kappa HD},\,
\sqrt\rho\,\kappa H
\right\}\\
&\ge c'\min\left\{
\sqrt{\kappa HD},\,
\kappa H
\right\}.
\end{aligned}
\end{equation*}
Combining all parameter ranges gives
\begin{equation*}
N_{\mathrm{pt}}\ge
c\min\left\{
\kappa H,\,
\sqrt{\kappa H\max\{H,D\}}
\right\}.
\end{equation*}
Together with the uniform upper bound from Section~\ref{sec:3} and the ordering in \eqref{eq:order}, this proves Theorem~\ref{theorem:iid}. \hfill$\square$

We can now compare the sufficient budget in \eqref{eq:sufficient} with the necessary one in \eqref{eq:necessary}.
When $2\le D/H\le\rho\kappa$, both arguments allow the same balancing choice
\begin{equation*}
b=t=D/H,\qquad \frac1b=\frac1t=\frac HD.
\end{equation*}
Both terms then equal $\sqrt{\kappa HD}$, so their sum and their minimum differ by only a constant factor.
Here $1/b$ is the cap imposed by the algorithm, whereas $1/t$ is the threshold used to test any candidate $\mathcal{P}_n$. For the continuous law \eqref{eq:weighted}, for example, the probability of $\alpha_i\ge1/t$ is zero when $t=b$. The algorithm achieves contraction by accumulating steps below the threshold.

Outside this range, the two choices need not agree.
At the low-confidence end, \eqref{eq:basic} already gives the required basic budget.
At the high-confidence end, \eqref{eq:threshold} caps the test parameter at $\rho\kappa$, while Algorithm~\ref{alg:weighted} switches to a constant stepsize for $D/H>\kappa/2$. Section~\ref{sec:5} examines how these transitions appear at finite parameter values.

\section{Numerical experiments}\label{sec:5}

We first compare the original and weighted arcsine rules at the upper endpoint. We then vary the confidence level to examine the three regimes in Theorem~\ref{theorem:iid}. Finally, we separate the effects of the cap and the density weighting.

We count one exact gradient evaluation per iteration. For small failure probabilities we use numerical inversion in the log domain, with Monte Carlo and importance sampling checks at selected points.
Appendices~\hyperref[sec:E]{E} and~\hyperref[sec:F]{F} describe the computations.

\subsection{Finite-step performance of the original arcsine rule}\label{sec:5.1}

Proposition~\ref{proposition:arcsine} identifies $\lambda=\kappa$ as an asymptotically worst curvature for the original rule. We test this direction at $\varepsilon=0.05$ for three condition numbers.
At the common budget $n=\operatorname{round}(10\sqrt\kappa)$, we compare the original arcsine law with the weighted law \eqref{eq:weighted} at $b=1$. The two rules have the same range of stepsizes and differ only in their sampling probabilities.

\begin{table}[!htb]
\centering\small
\caption{Failure probability at the upper endpoint for the same iteration budget.}\label{tab:endpoint}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrr}
\toprule
$\kappa$ & Steps & Original arcsine & Weighted arcsine \\
\midrule
$10^3$ & 316 & 37.56\% & 6.30\% \\
$10^4$ & 1,000 & 43.10\% & 2.93\% \\
$10^5$ & 3,162 & 46.15\% & 0.80\% \\
\bottomrule
\end{tabular}}
\end{table}

As $\kappa$ grows, the failure probabilities for the original rule in Table~\ref{tab:endpoint} approach the $50\%$ limit in Proposition~\ref{proposition:arcsine} for $n=o(\kappa)$ with $n\to\infty$.
Reweighting substantially reduces the failure probability at the same budget.

How many steps does the original rule need at $\delta=0.05$?
We use numerical inversion to locate a budget $\widehat n_{\mathrm{arc}}$ at which the failure probability at $\lambda=\kappa$ drops through this threshold.
Table~\ref{tab:crossing} compares $\widehat n_{\mathrm{arc}}/\kappa$ with the limiting worst-case ratio $6.676$ from Proposition~\ref{proposition:arcsine}.

\begin{table}[!htb]
\centering\small
\caption{Iteration counts for the original arcsine rule and the asymptotic prediction.}\label{tab:crossing}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrr}
\toprule
$\kappa$ & $\widehat n_{\mathrm{arc}}$ & $\widehat n_{\mathrm{arc}}/\kappa$ & Asymptotic limit \\
\midrule
$10^3$ & 6,110 & 6.110 & 6.676 \\
$10^4$ & 64,374 & 6.437 & 6.676 \\
$10^5$ & 658,106 & 6.581 & 6.676 \\
\bottomrule
\end{tabular}}
\end{table}

The observed ratios increase toward the predicted constant. We next turn to the weighted rule, for which the upper endpoint alone may miss the largest failure probability.

\subsection{How confidence affects iteration complexity}\label{sec:5.2}

For fixed condition number and accuracy, Theorem~\ref{theorem:iid} predicts three regimes as the confidence level rises.
We take $\kappa=65\,536$, consider $H=16$ and $H=4096$, and increase $D=\log(1/\delta)$.

Algorithm~\ref{alg:weighted} prescribes the cap using $D/H$. To examine the confidence dependence independently of this choice, we also search over the same 61 values of $b$ for each pair $(H,D)$,
\begin{equation*}
b=2^{j/4},\qquad j=0,1,\ldots,60.
\end{equation*}
We rank the candidates by estimating the budget each needs on a finite grid of curvatures. We then check the selected law on a finer grid and compare its estimated budget with the constant-stepsize budget (\hyperref[sec:F.1]{Appendix~F.1}).
This procedure is independent of the complexity formula in Theorem~\ref{theorem:iid}.

In Figure~\ref{fig:confidence}, the circles show the smaller of these two budgets. They are estimates on a scalar grid and need not equal $N_{\mathrm{pt}}$.
At each tested value of $D$, the shaded band brackets $N_{\mathrm{quad}}$ by \eqref{eq:order}. Its lower edge uses a per-instance lower bound valid for all IID laws, and its upper edge uses a bound on $N_{\mathrm{all}}$.
We evaluate both bounds in floating point without certified rounding (Appendices~\hyperref[sec:F.3]{F.3} and~\hyperref[sec:F.4]{F.4}).

\begin{figure}[!htb]
\centering
\includegraphics[width=\linewidth]{IID_Confidence.pdf}
\caption{Normalized budget $n/(H\sqrt\kappa)$ versus $D/H$ on logarithmic axes.
Only panel (b) shows Algorithm~\ref{alg:weighted} with its prescribed cap (orange). The blue curve uses the smaller of the uniform bounds for the selected cap and the constant step.
Vertical lines mark changes in the order of growth. The dark line shows where Proposition~\ref{proposition:exact} guarantees exact optimality.}\label{fig:confidence}
\end{figure}

\subsubsection{Accuracy-dominated regime}\label{sec:5.2.1}

For $D\le H$, Theorem~\ref{theorem:iid} gives an optimal budget of order $\sqrt\kappa H$. To isolate the effect of confidence when accuracy is more demanding, we fix $b=1$ in the weighted arcsine rule.
For several values of $H$, we compare the budgets at $D=1$ and $D=16$.

\begin{table}[!htb]
\centering\small
\caption{Effect of increasing confidence in the accuracy-dominated regime.}\label{tab:accuracy}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrr}
\toprule
$H$ & $D=1$ & $D=16$ & Budget ratio \\
\midrule
64 & 13,925 & 27,849 & 2.000 \\
256 & 53,366 & 80,047 & 1.500 \\
1,024 & 209,384 & 261,223 & 1.248 \\
4,096 & 829,967 & 931,923 & 1.123 \\
\bottomrule
\end{tabular}}
\end{table}

At $H=4096$, reducing the allowed failure probability from about $0.368$ to $1.13\times10^{-7}$ increases the budget by only $12.3\%$ (Table~\ref{tab:accuracy}). As $H$ grows, the same change in confidence has less effect on the budget.

\begin{samepage}
Interior curvatures matter even at $H=D=16$. With $b=1$, the estimated log failure probabilities at 18,920 steps are $-54.69$ and $-22.43$ at the endpoints, but $-15.99954$ at $\lambda=64\sqrt{2}$, just above the target $-16$.
One more step gives $-16.00036$ there. The circle in Figure~\ref{fig:confidence}(b) uses $b=2$ and gives 13,495 steps.\par
\end{samepage}

\subsubsection{Confidence-dominated regime}\label{sec:5.2.2}

For $H<D<\kappa H$, Theorem~\ref{theorem:iid} gives $N_{\mathrm{quad}}=\Theta(\sqrt{\kappa HD})$. At fixed $\kappa$ and $H$, square-root growth in $D$ provides a reference slope of $1/2$ on logarithmic axes.
We fit lines to the per-instance lower bound, the scalar grid estimate, and the uniform upper bound at eight geometrically spaced points in $2\le D/H\le256$.
Table~\ref{tab:slopes} reports the fitted slopes over this finite range.

\begin{table}[!htb]
\centering\small
\caption{Fitted exponents for the dependence of the iteration count on $D$ in the intermediate regime.}\label{tab:slopes}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrrr}
\toprule
$H$ & \shortstack{Reference\\exponent} & \shortstack{Per-instance\\lower bound} & \shortstack{Grid\\estimate} & \shortstack{Uniform\\upper bound} \\
\midrule
16 & 0.500 & 0.488 & 0.522 & 0.474 \\
4,096 & 0.500 & 0.487 & 0.512 & 0.498 \\
\bottomrule
\end{tabular}}
\end{table}

\begin{samepage}
At both accuracy levels the fitted slopes are consistent with square-root growth. For $H=16$, a fourfold increase in $D$ from 256 to 1,024 raises the grid estimate from 64,764 to 133,664 steps, a factor of about 2.06.\par
\end{samepage}

The prescribed cap can yield a larger grid estimate.
For $H=16$, the fitted exponent for Algorithm~\ref{alg:weighted} over the same range is 0.650. At $D=4096$, the algorithm sets $b=256$, giving a grid estimate of 585,108 steps.
The search selects $b\approx1448$, reducing the estimate to 244,588 steps.

The downturn of the orange curve in Figure~\ref{fig:confidence}(b) also reflects this choice of cap. As $D$ increases, Algorithm~\ref{alg:weighted} changes the distribution and eventually switches to a constant step.
The optimal budget itself cannot decrease with $D$, since every rule that meets a stricter confidence requirement also meets a weaker one.
Table~\ref{tab:ranges} in \hyperref[sec:F.5]{Appendix~F.5} reports slopes for other fitting ranges.

\subsubsection{Very high confidence}\label{sec:5.2.3}

As confidence increases further, the search favors smaller caps and eventually selects the best constant stepsize.
For $\kappa=65\,536$ and $H=16$, this stepsize requires
\begin{equation*}
n_0=
\left\lceil
\frac{H}{\log((\kappa+1)/(\kappa-1))}
\right\rceil
=524\,288.
\end{equation*}
In our sweep, the search procedure first selects the constant stepsize at $D=65\,536$ and continues to select it at all higher tested values of $D$.

Proposition~\ref{proposition:exact} gives a guarantee over all IID laws. Whenever
\begin{equation*}
D>(524\,288-1)\log2,
\end{equation*}
all three optimal iteration counts equal 524,288 exactly.
The search thus switches before the sufficient condition holds. It cannot identify the earliest confidence level at which the constant step becomes optimal over all IID laws.

\subsection{Effects of the stepsize cap and density weighting}\label{sec:5.3}

Section~\ref{sec:3} combines a stepsize cap with a change in the sampling probabilities.
To separate their effects, we generalize the weight in \eqref{eq:weighted} to
\begin{equation*}
w(z)=1-az^{-1/8},
\end{equation*}
where $a\in\{0,1/2\}$. Combining these choices with $b=1$ and $b=\max\{1,D/H\}$ gives four stepsize distributions.

\begin{table}[!htb]
\centering\small
\caption{Stepsize distributions in the ablation study.}\label{tab:rules}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrr}
\toprule
Distribution & Cap parameter $b$ & Weight parameter $a$ \\
\midrule
Original arcsine & $1$ & $0$ \\
Cap only & $\max\{1,D/H\}$ & $0$ \\
Weight only & $1$ & $1/2$ \\
Cap and weight & $\max\{1,D/H\}$ & $1/2$ \\
\bottomrule
\end{tabular}}
\end{table}

We use the parameters in Table~\ref{tab:rules} directly, without searching over the cap or switching to a constant stepsize.

\subsubsection{Contraction at different curvatures}\label{sec:5.3.1}

We first examine how the two choices affect a single step.
Set $\kappa=10^4$, $\varepsilon=0.05$, and $\delta=0.001$. For a normalized curvature $\lambda$, define
\begin{equation*}
\mu_\lambda=-\mathbb E\log|1-\alpha\lambda|,
\qquad
\sigma_\lambda=
\sqrt{\operatorname{Var}(\log|1-\alpha\lambda|)}.
\end{equation*}
A larger mean log contraction $\mu_\lambda$ means faster contraction on average in that direction.
The standard deviation $\sigma_\lambda$ measures fluctuations in the one-step change in log error.

\begin{table}[!htb]
\centering\small
\caption{One-step contraction under the four stepsize distributions.}\label{tab:statistics}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrrr}
\toprule
Distribution & $\mathbb E\alpha$ & $\mu_1$ & $\mu_\kappa$ & $\sigma_\kappa$ \\
\midrule
Original arcsine & 0.0100 & 0.0200 & 0.0200 & 3.0783 \\
Cap only & 0.0066 & 0.0075 & 0.0304 & 3.0533 \\
Weight only & 0.0071 & 0.0134 & 0.1814 & 2.9895 \\
Cap and weight & 0.0048 & 0.0054 & 0.2053 & 2.9653 \\
\bottomrule
\end{tabular}}
\end{table}

Table~\ref{tab:statistics} shows that the original arcsine law gives equal mean log contraction at the two endpoints.
At high curvature, however, the fluctuations far exceed the mean contraction.
Capping the stepsize increases mean contraction at high curvature while slowing contraction at low curvature, as suggested by Section~\ref{sec:3.1}.

Weighting alone raises $\mu_\kappa$ from 0.0200 to 0.1814, a factor of about 9.1, while reducing $\sigma_\kappa$ by only about $2.9\%$. Thus weighting mainly offsets fluctuations by increasing mean log contraction, as suggested by the moment estimates in Section~\ref{sec:3.2}.

\subsubsection{Budgets on the scalar grid and failures on a fixed quadratic}\label{sec:5.3.2}

Figure~\ref{fig:ablation}(a) compares the four rules using the scalar grid procedure of Section~\ref{sec:5.2} at $\kappa=65\,536$ and $H=16$.
Weighting alone reduces the budget substantially at $D/H=1$, but the budget rises steeply as confidence increases.
With the cap alone, the estimated budget stays between four and five million steps.
Combining the two changes gives the smallest grid estimate among the four rules at each tested ratio, tying with weighting alone at $D/H=1$.
At $D/H=256$, the combined rule still needs an estimated 585,108 steps, more than the 524,288 steps for the constant rule.

Does the cap still help when one sequence must control several directions?
In Figure~\ref{fig:ablation}(b) we return to $\kappa=10^4$, $\varepsilon=0.05$, and $\delta=0.001$ from Section~\ref{sec:5.3.1}. We use the nine-dimensional quadratic with
\begin{equation*}
A=\operatorname{diag}\left(10^{j/2}\right)_{j=0}^{8},
\qquad x_0-x^\star=\tfrac13(1,\ldots,1)^\top.
\end{equation*}
For each rule we generate 100,000 independent paths. All nine directions on a path share the same stepsizes.
At each budget $n$, we record the fraction of paths with $\|x_n-x^\star\|_2>\varepsilon\|x_0-x^\star\|_2$ (Table~\ref{tab:matrix}, \hyperref[sec:F.6]{Appendix~F.6}).

\begin{figure}[!htb]
\centering
\includegraphics[width=\linewidth]{IID_Ablation.pdf}
\caption{Effects of the cap and density weighting.
Panel (a) shows the estimated budget on a scalar grid as confidence increases. The dotted line gives the constant-stepsize budget.
Panel (b) shows empirical failure rates on the fixed nine-dimensional quadratic. The dotted line marks the target failure probability. Error bars give simultaneous $95\%$ confidence intervals.}\label{fig:ablation}
\end{figure}

The cap alone misses the target at all four budgets. At 2,500 steps, weighting alone gives 303 failures in 100,000 paths. Adding the cap reduces this count to 37, a factor of about 8.2.
For the combined rule, the simultaneous $95\%$ confidence interval after adjustment for multiple comparisons is $[0.0216\%,0.0588\%]$, entirely below the target of $0.1\%$.

\newpage
\section{Conclusion}\label{sec:6}

The arcsine law equalizes mean log contraction across curvatures. At a finite budget, the fluctuations around those means matter as well. Giving up some contraction at low curvatures to strengthen it at high curvatures can substantially reduce the risk of failure.

How often a stepsize falls in a given interval matters in two ways.
Fix the accuracy and the failure probability $\delta<1/2$. To match the Chebyshev budget to leading order as $\kappa$ grows, every successful path on the quadratic in \hyperref[sec:C]{Appendix~C} would eventually need an odd number of stepsizes in each of two disjoint intervals. Under IID sampling, the probability that both counts are odd is at most $1/2$.
As confidence increases, the risk of missing all large steps also limits acceleration whenever smaller steps alone cannot supply enough contraction.

For fixed $H,D\ge1$, Theorem~\ref{theorem:iid} and Proposition~\ref{proposition:gap} bound $N_{\mathrm{quad}}/N_{\mathrm{Ch}}$ above by a constant and away from one for large $\kappa$. Whether this ratio converges, and how its limiting value would depend on accuracy and confidence, remain open.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
The author used ChatGPT (OpenAI) to assist with translation, editing, literature searches, the development and checking of mathematical arguments, and numerical verification. The author takes responsibility for the content of the article.
\bibliographystyle{elsarticle-num}
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\raggedright
\bibliography{references}
\endgroup

\appendix
\renewcommand{\theHequation}{app.\Alph{section}.\arabic{equation}}
\renewcommand{\theHtable}{app.\Alph{section}.\arabic{table}}
\renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}

\section{Arcsine integrals and proof of Lemma~\ref{lemma:moment}}\label{sec:A}

Let $Z=1+(K-1)\sin^2(\theta/2)$, where $\theta$ is uniform on $[0,\pi]$. Write $\ell=1+(K-1)\sin^2(\phi/2)$ and $q=(\sqrt K-1)/(\sqrt K+1)$. Factoring $Z-\ell$ into two sine factors and writing $Z$ as a constant times $|1-qe^{i\theta}|^2$ gives
\begin{equation*}
|1-\ell/Z|=
 q\,\frac{|1-e^{i(\theta+\phi)}||1-e^{i(\theta-\phi)}|}
 {|1-qe^{i\theta}|^2}.
\end{equation*}
Write $Y=Y_\ell$. For $0<\rho<1$, taking real parts in the power series for the logarithm gives
\begin{equation*}
\log|1-\rho e^{iv}|=-\sum_{k\ge1}\rho^k\cos(kv)/k.
\end{equation*}
Applying this identity to the three factors gives the following expansion in $L^2([0,\pi])$.
\begin{equation*}
Y=\log q-2\sum_{k\ge1}\frac{\cos(k\phi)-q^k}{k}\cos(k\theta).
\end{equation*}
For the boundary terms, first multiply the exponentials on the unit circle by $\rho<1$ and then let $\rho\uparrow1$. The coefficients converge in $\ell^2$, and the functions converge pointwise away from the singularities.
The expansion thus also holds at $\phi=0,\pi$. By orthogonality,
\begin{equation}
\label{eq:arcsine-moments}
\mathbb E_{\omega_K} Y=\log q,\qquad
 \mathbb E_{\omega_K}Y^2
 =\log^2 q+2\sum_{k\ge1}\frac{(\cos(k\phi)-q^k)^2}{k^2}
 \le C\sqrt{\ell/K}.
\end{equation}
For the last bound, use $|1-\cos(k\phi)|\le\min(2,k\phi)$ and $1-q^k\le\min(1,k(1-q))$. Split the respective sums at the reciprocals of the two scales.
The series is at most $C(\phi+1-q)$, with $\phi\le\pi\sqrt{(\ell-1)/(K-1)}$ and $\log^2 q\le C/K$.

For $0<\gamma<1/2$, use the decomposition in \eqref{eq:weight-split} with $w_*=w_\gamma(\ell/2)$.
Since $w_*\ge1-2^{\gamma-1}>0$, the first term $w_*(-\log q)$ is at least $2(1-2^{\gamma-1})/\sqrt K$, which suffices for $\ell<8$.
For $\ell\ge8$, on $[\ell/8,\ell/4]$ we have $Y\ge\log3$ and $w_*-w_\gamma(Z)\ge (4^\gamma-2^\gamma)\ell^{-\gamma}/2$.
The density in \eqref{eq:arcsine} is at least $1/(\pi\sqrt{zK})$, so this interval has probability at least $c\sqrt{\ell/K}$.
Since $1/2\le w_\gamma(Z)\le1$, normalization now gives
\begin{equation*}
-\mathbb E_{\nu_{K,\gamma}}Y\ge c_\gamma\ell^{1/2-\gamma}/\sqrt K,
\qquad
\mathbb E_{\nu_{K,\gamma}}Y^2\le C\sqrt{\ell/K}.
\end{equation*}
For $s=a\ell^{-\gamma}$, $0<a\le1$, we have $sY_+\le a\ell^{-\gamma}\log\ell\le a/(e\gamma)$, where $u_+=\max(u,0)$. Using $e^u\le1+u+u^2e^{u_+}/2$ yields
\begin{equation*}
\mathbb E_{\nu_{K,\gamma}}e^{sY}
 \le1-(c_\gamma a-C_\gamma a^2)\ell^{1/2-2\gamma}/\sqrt K.
\end{equation*}
Taking $\gamma=1/8$ and a sufficiently small absolute constant $a$ proves \eqref{eq:moment}. \hfill$\square$

\section{From pointwise success to a bound on the frequency of large steps}\label{sec:B}

We prove Lemma~\ref{lemma:frequency}. Set $\beta_i=1/\alpha_i$ and $\mu=\sum_{i=1}^n\mathcal L(\beta_i)$, where $\mathcal L(\beta_i)$ is the law of $\beta_i$. Then $M(t)=\mu([1,t])$ and $Q(t)=\int\min\{1,t/\beta\}\,d\mu(\beta)$. Both equal $n$ for $t>\kappa$. To compare frequencies at different thresholds, set $A_n=n/\sqrt\kappa$ and let
\begin{equation*}
B_*=\sup_{1\le t\le\kappa}\frac{M(t)}{1+A_n\sqrt t}.
\end{equation*}
The inequality $M(t)\le B_*(1+A_n\sqrt{t})$ extends to $t>\kappa$ because $M(t)=M(\kappa)$ there. Substitution into \eqref{eq:tail-count} gives, for every $s\ge1$,
\begin{equation}
\label{eq:count-integral}
Q(s)\le B_* s\int_s^\infty\frac{1+A_n\sqrt t}{t^2}\,dt
 =B_*(1+2A_n\sqrt s).
\end{equation}
Below, $C$ denotes an absolute constant that may change from line to line.
It suffices to prove $B_*\le C+C\sqrt{B_*}$. This gives $B_*\le C$, and \eqref{eq:count-integral} then implies \eqref{eq:frequency}.

\subsection{Testing large steps with a distribution over curvatures}\label{sec:B.1}

Fix $2\le T\le\kappa/4$ and choose the test distribution
\begin{equation*}
d\pi_T(\lambda)=\frac{\sqrt{T\kappa}\,d\lambda}
 {\pi\lambda\sqrt{(\lambda-T)(\kappa-\lambda)}},
 \qquad T<\lambda<\kappa .
\end{equation*}
Under this law, $1/\lambda$ has the arcsine distribution on $[1/\kappa,1/T]$. For $Y=\log|1-\lambda/\beta|$, we have
\begin{equation}
\label{eq:test-mean}
\int Y\,d\pi_T\ge
 \log\frac{\sqrt\kappa-\sqrt T}{\sqrt\kappa+\sqrt T}
 \ge-C\sqrt{T/\kappa}.
\end{equation}
Indeed, put $Z=\kappa/\lambda$ and $\ell=\kappa/\beta$. If $\beta\in[T,\kappa]$, take $K=\kappa/T$ in \eqref{eq:arcsine-moments} to obtain equality in the first bound in \eqref{eq:test-mean}. If $\beta<T$, then $\ell>K$ and the log multiplier increases with $\ell$ for every $Z$. This is also the dual property of the arcsine distribution \cite{apArcsine}.

For $\beta\le T/2$, replace $Y$ by $\widetilde Y=(\log3)\mathbf1_{\{\lambda\ge2T\}}$. Otherwise set $\widetilde Y=Y$. In both cases $\widetilde Y\le Y$. In the first case $\pi_T([2T,3T])\ge c>0$, so $\int\widetilde Y\,d\pi_T\ge c'>0$. Integration yields
\begin{equation}
\label{eq:test-lower}
\iint\widetilde Y\,d\mu\,d\pi_T
 \ge cM(T/2)-CA_n\sqrt T.
\end{equation}
For each fixed curvature with $\int\widetilde Y^2\,d\mu<\infty$, let $S=\sum_{i=1}^n\widetilde Y(\lambda,\beta_i)$. On the success event, $S\le-H$. If $\mathbb ES>0$, then on this event $|S-\mathbb ES|\ge\mathbb ES$. Hence $\operatorname{Var}S\ge(1-\delta)(\mathbb ES)^2$. If the mean is nonpositive, the upper bound below holds automatically.
Independence gives
\begin{equation}
\label{eq:test-upper}
\int\widetilde Y\,d\mu\le
 (1-\delta)^{-1/2}\left(\int\widetilde Y^2\,d\mu\right)^{1/2}.
\end{equation}
The integral estimates in the next subsection show that the second moment is finite for $\pi_T$-almost every curvature.
They also justify the exchange of integrals in \eqref{eq:test-lower}. This avoids having to exclude individual logarithmic singularities when the inverse stepsizes have atoms.

\subsection{Integrating the second-moment bound}\label{sec:B.2}

We bound the integral of the right-hand side of \eqref{eq:test-upper} against $\pi_T$.
Let $x=\lambda/T$ and $K=\kappa/T\ge4$. Then $d\pi_T=dx/(\pi x\sqrt{x-1}\sqrt{1-x/K})$, where we keep the notation $\pi_T$ in the new coordinates.
For $R=2^j\le K$, $j\ge0$, write $x=Rv$ on $I_R=[R,\min(2R,K)]$. Extend the density in $v$ by zero outside the transformed interval.
Its $L^{3/2}$ norm on $[1,2]$ is at most $CR^{-1/2}$. For $R=1$, the only possible singular factor is $(v-1)^{-1/2}$. For $R\ge2$, the density is at most $CR^{-1/2}(1-Rv/K)^{-1/2}$. The last factor is bounded if $K/R\ge4$. Otherwise, a linear change of variables gives the uniform norm bound.

In particular, $\pi_T(I_R)\le CR^{-1/2}$ and
\begin{equation*}
\int_{I_R}\widetilde Y^2\,d\pi_T
 \le CR^{-1/2}(1+j)^2\min(1,4RT/\beta).
\end{equation*}
For $\beta\le T/2$, use the constant bound after truncation.
For $T/2<\beta\le4RT$, write $Y=\log(RT/\beta)+\log|v-\beta/(RT)|$. The first term is $O(1+j)$ in absolute value.
The second has uniformly bounded $L^6$ norm on $[1,2]$, since the shift lies in $[0,4]$ and $|\log|v||^6$ is integrable near zero.
Apply H\"older's inequality to the density and $Y^2$. For $\beta>4RT$, use $|Y|\le4RT/\beta$.

By the Cauchy--Schwarz inequality, Tonelli's theorem, and \eqref{eq:count-integral},
\begin{equation*}
\begin{aligned}
 \int_{I_R}\!\left(\int\widetilde Y^2d\mu\right)^{1/2}d\pi_T
 &\le CR^{-1/2}(1+j)\sqrt{Q(4RT)}\\
 &\le C2^{-j/4}(1+j)\sqrt{B_*(1+A_n\sqrt T)}.
 \end{aligned}
\end{equation*}
Since $\delta\le e^{-1}$, the factor $(1-\delta)^{-1/2}$ in \eqref{eq:test-upper} is bounded by an absolute constant.
Summing over $j$ and combining with \eqref{eq:test-lower} gives
\begin{equation*}
cM(T/2)\le CA_n\sqrt T+C\sqrt{B_*(1+A_n\sqrt T)}.
\end{equation*}
For $1\le t\le\kappa/8$, take $T=2t$ and divide by $1+A_n\sqrt t$. For $t>\kappa/8$, use $M(t)\le n\le\sqrt8 A_n\sqrt t$. Taking the supremum over $t$ gives $B_*\le C+C\sqrt{B_*}$ and completes the proof of Lemma~\ref{lemma:frequency}. \hfill$\square$

\section{The Chebyshev benchmark and the strict gap for IID stepsizes}\label{sec:C}

We prove Proposition~\ref{proposition:gap}. For each budget, we first construct a quadratic on which no sequence can improve on the Chebyshev error. We then show that IID sampling cannot reproduce the required sign changes often enough, even at budgets slightly above the Chebyshev minimum.

\subsection{A fixed quadratic for each budget}

Let $T_n$ denote the Chebyshev polynomial of the first kind. Put
$c_\kappa=(\kappa+1)/(\kappa-1)$ and $a_\kappa=\operatorname{arcosh}(c_\kappa)$. The normalized Chebyshev polynomial on $[1,\kappa]$ is \cite{young1953,agarwal2021}
\begin{equation*}
P_n^{\mathrm{Ch}}(\lambda)=
\frac{T_n((\kappa+1-2\lambda)/(\kappa-1))}{T_n(c_\kappa)}.
\end{equation*}
Its roots lie in $[1,\kappa]$, and their reciprocals give the normalized stepsizes. Its maximum absolute value on this interval is $r_n=1/T_n(c_\kappa)=1/\cosh(na_\kappa)$. Thus
\begin{equation}
\label{eq:chebyshev}
N_{\mathrm{Ch}}=
\left\lceil\frac{\operatorname{arcosh}(e^H)}
{\operatorname{arcosh}(c_\kappa)}\right\rceil .
\end{equation}

Fix any $n\ge1$. At the alternation points
\begin{equation*}
\lambda_i=1+(\kappa-1)\sin^2\!\left(\frac{i\pi}{2n}\right),
\qquad 0\le i\le n,
\end{equation*}
we have $P_n^{\mathrm{Ch}}(\lambda_i)=(-1)^i r_n$.
Let $l_i$ be the Lagrange basis polynomial for node $\lambda_i$. Since the nodes are positive and increasing, $l_i(0)$ has sign $(-1)^i$. Interpolating $P_n^{\mathrm{Ch}}$ at zero shows that the weights $w_i=r_n|l_i(0)|$ sum to one.

Choose the Hessian $A=m\operatorname{diag}(\lambda_0,\ldots,\lambda_n)$ and the unit initial error $(\sqrt{w_0},\ldots,\sqrt{w_n})^\top$ before sampling.
For every realization of the stepsizes, $P_n$ has degree at most $n$ and $P_n(0)=1$.
Interpolating it at zero gives $\sum_{i=0}^n w_i(-1)^iP_n(\lambda_i)=r_n$. Expanding a square now yields
\begin{equation}
\label{eq:alternation-error}
\frac{\|x_n-x^\star\|_2^2}{\|x_0-x^\star\|_2^2}
=\sum_{i=0}^n w_iP_n(\lambda_i)^2
=r_n^2+\sum_{i=0}^n w_i\bigl((-1)^iP_n(\lambda_i)-r_n\bigr)^2 .
\end{equation}
For $n<N_{\mathrm{Ch}}$, we have $r_n>\varepsilon$, so every path fails on this fixed instance. Conversely, taking $N_{\mathrm{Ch}}$ deterministic Chebyshev steps and then using $2/(1+\kappa)$ at every subsequent step meets the uniform requirement. This proves the two equalities in Proposition~\ref{proposition:gap}.

\subsection{Two sign changes under IID sampling}

Let $n\ge2$ be feasible for the per-instance IID requirement. If $P_n$ has signs $+,-,+$ at $\lambda_0,\lambda_1,\lambda_2$, then each of the two disjoint intervals
\begin{equation*}
I_i=(1/\lambda_i,1/\lambda_{i-1}),\qquad i=1,2,
\end{equation*}
must contain an odd number of stepsizes, counting repetitions. Indeed, a factor $1-\alpha_j\lambda$ changes sign between consecutive nodes precisely when $\alpha_j$ lies in the corresponding interval. A draw at an endpoint makes a node value zero and rules out the strict sign pattern. Zero and negative stepsizes cause no sign change.

At least one of $I_1,I_2$ has one-draw probability $p\le1/2$ under $\mathcal{P}_n$. The number $X$ of draws in that interval is binomial with parameters $n,p$, so
\begin{equation*}
\Pr\{X\text{ is odd}\}
=\frac{1-\mathbb E[(-1)^X]}2
=\frac{1-(1-2p)^n}2\le\frac12.
\end{equation*}
Thus the probability of the strict sign pattern is at most $1/2$. Since success on our fixed quadratic has probability at least $1-\delta>1/2$, there is a successful path with $(-1)^iP_n(\lambda_i)\le0$ for some $i\le2$.
On that path, \eqref{eq:alternation-error} gives $\varepsilon^2-r_n^2\ge w_i r_n^2$.

For each of the first three nodes, the Lagrange product gives
\begin{equation*}
w_i=r_n\prod_{j\ne i}\frac{\lambda_j}{|\lambda_j-\lambda_i|}
\ge r_n\lambda_i^{-i}\ge r_n/\lambda_2^2.
\end{equation*}
Each factor with $j>i$ exceeds one, and each with $j<i$ is at least $1/\lambda_i$ since $\lambda_j\ge1$.
Consequently every feasible IID budget $n\ge2$ satisfies
\begin{equation}
\label{eq:parity-gap}
\varepsilon^2-r_n^2\ge r_n^3/\lambda_2^2 .
\end{equation}

Suppose now that along some sequence $\kappa\to\infty$ the optimal budget $n=N_{\mathrm{quad}}$ satisfies $n/N_{\mathrm{Ch}}\to1$.
Since $a_\kappa=\log((\sqrt\kappa+1)/(\sqrt\kappa-1))\sim2/\sqrt\kappa$, \eqref{eq:chebyshev} gives
\begin{equation*}
na_\kappa\longrightarrow u=\operatorname{arcosh}(e^H)>0,
\qquad n/\sqrt\kappa\longrightarrow u/2 .
\end{equation*}
Hence $r_n\to\varepsilon$ and $\lambda_2=1+(\kappa-1)\sin^2(\pi/n)\to1+4\pi^2/u^2$.
The left side of \eqref{eq:parity-gap} tends to zero, while the right side has a positive limit.
This contradicts feasibility. Since $N_{\mathrm{all}}\ge N_{\mathrm{quad}}\ge N_{\mathrm{Ch}}$, the strict lower limit follows. \hfill$\square$

\section{Pointwise complexity of the original arcsine rule}\label{sec:D}

We prove Proposition~\ref{proposition:arcsine}. Set $K=\kappa$ and $\ell=\lambda$ in \hyperref[sec:A]{Appendix~A}. Let $\phi_\kappa\in[0,\pi]$ denote the angle corresponding to the curvature.
With $q=(\sqrt\kappa-1)/(\sqrt\kappa+1)$ and $Y=\log|1-\lambda\alpha|$, \eqref{eq:arcsine-moments} gives
\begin{equation*}
\mathbb E Y=\log q\sim-2/\sqrt\kappa,\qquad
\operatorname{Var}Y=
2\sum_{k\ge1}\frac{(\cos(k\phi_\kappa)-q^k)^2}{k^2}.
\end{equation*}
Along any sequence with $\phi_\kappa\to\phi$, dominated convergence and the identity $\sum_{k\ge1}(1-\cos(kv))/k^2=\pi v/2-v^2/4$ for $0\le v\le2\pi$ yield $\operatorname{Var}Y\to\pi\phi$. In particular, $\lambda=\kappa$ corresponds to $\phi=\pi$. In the factorization in \hyperref[sec:A]{Appendix~A}, the two log-sine terms in the numerator are translates of a periodic function.
The absolute value of the log of the denominator is bounded by $C(1+|\log\theta|)$ for $\kappa\ge2$, since $|1-qe^{i\theta}|^2=(1-q)^2+2q(1-\cos\theta)$ and $q$ is bounded away from zero. The third absolute central moment is therefore uniformly bounded.

Fix $H>0$ and suppose $n/\kappa\to u\in(0,\infty)$. For $\phi>0$, the variance is bounded away from zero.
Applying the Berry--Esseen inequality \cite{shevtsova2011} to $\sum_{i=1}^n Y_i$ gives
\begin{equation*}
\Pr\{|P_n(\lambda)|>e^{-H}\}\longrightarrow
1-\Phi\left(\frac{2\sqrt u}{\sqrt{\pi\phi}}\right).
\end{equation*}
For $\phi=0$, we have $\operatorname{Var}Y\to0$ and $(-H-n\log q)/\sqrt n\to2\sqrt u>0$. Chebyshev's inequality then gives a limiting failure probability of zero.
For each $\kappa$, choose a curvature whose failure probability lies within $1/\kappa$ of the supremum.
Take a subsequence realizing the limit superior of these probabilities and then a further subsequence along which the angles converge.
The largest of the limits above occurs at $\phi=\pi$, and the upper endpoint attains it.
Hence
\begin{equation}
\label{eq:endpoint}
\sup_{\lambda\in[1,\kappa]}\Pr\{|P_n(\lambda)|>\varepsilon\}
\longrightarrow 1-\Phi(2\sqrt u/\pi).
\end{equation}
We must also exclude shorter budgets.
If $n\to\infty$ but $n=o(\kappa)$, the standardized threshold at the upper endpoint tends to zero, so the failure probability tends to $1/2$. If $n$ stays bounded, the inequality $\prod_i(1-\alpha_i)\ge1-\sum_i\alpha_i$ and the identity $\mathbb E\alpha_i=1/\sqrt\kappa$ bound the success probability at curvature $1$ by $n/((1-\varepsilon)\sqrt\kappa)$, which tends to zero.

Let $u_*=\pi^2[\Phi^{-1}(1-\delta)]^2/4$. For any $u>u_*$, \eqref{eq:endpoint} makes $\lceil u\kappa\rceil$ feasible for all sufficiently large $\kappa$. If a sequence of feasible budgets satisfied $\liminf n/\kappa<u_*$, we could take a subsequence along which this ratio tends to a point in $[0,u_*)$. This would contradict the failure probability limits in the three cases above.
This proof does not assume that the failure probability decreases with $n$. \hfill$\square$

\section{Endpoint probabilities and one-step statistics}\label{sec:E}

The computations for Tables~\ref{tab:endpoint}, \ref{tab:crossing}, and~\ref{tab:statistics} reduce to one-dimensional integrals.
Let $x=\log\tan(\theta/2)$. Then $Z=(1+Ke^{2x})/(1+e^{2x})$. With the weighting parameter $a$ from Section~\ref{sec:5.3}, the density of $x$ is proportional to $(1-aZ^{-1/8})/(\pi\cosh x)$. Writing $Y_\lambda=\log|1-\lambda/(bZ)|$, we obtain
\begin{equation*}
Y_\kappa=\log(K-1)-\log(1+Ke^{2x}),\qquad
Y_1=\log\frac{b-1+(\kappa-1)e^{2x}}{b+\kappa e^{2x}} .
\end{equation*}
Integrating $\alpha$, $Y_1$, $Y_\kappa$, and $Y_\kappa^2$ gives the statistics in Table~\ref{tab:statistics}. Let $\varphi(u)=\mathbb E e^{iuY_\kappa}$. By the inversion formula for distribution functions \cite{gilpelaez1951}, the failure probability at the upper endpoint is
\begin{equation*}
p_n(\kappa)=\frac12+\frac1\pi\int_0^\infty
\frac{\operatorname{Im}\{e^{iuH}\varphi(u)^n\}}{u}\,du.
\end{equation*}
For Tables~\ref{tab:endpoint} and~\ref{tab:crossing}, we split $x\in[-48,48]$ into intervals of length 2 and use 24-point Gauss--Legendre quadrature on each.
For $v=\pi\sqrt{n_{\mathrm{ref}}}u$, we use 200 nodes on $[0,24]$. We take $n_{\mathrm{ref}}=n$ in Table~\ref{tab:endpoint} and $n_{\mathrm{ref}}=6\kappa$ in Table~\ref{tab:crossing}. For Table~\ref{tab:crossing} we bisect $[4\kappa,9\kappa]$ and check adjacent budgets to verify $p_{n-1}(\kappa)>0.05$ and $p_n(\kappa)\le0.05$. This procedure locates one threshold crossing at this endpoint.

Extending the integration intervals to $[-56,56]$ and $[0,36]$ and increasing the node counts to 36 per subinterval and 300 overall leaves the displayed values in Table~\ref{tab:endpoint} and the crossing budgets in Table~\ref{tab:crossing} unchanged.
Table~\ref{tab:statistics} uses 40 nodes per subinterval on $[-48,48]$.

\section{Confidence levels and ablation experiments}\label{sec:F}

\subsection{Candidate distributions and pointwise budget search}\label{sec:F.1}

For given $b$ and $a$, we draw stepsizes as in \eqref{eq:weighted} with $w(z)=1-az^{-1/8}$. Write $p_n(\lambda)=\Pr\{|P_n(\lambda)|>e^{-H}\}$. The pointwise estimate uses the maximum of $p_n(\lambda)$ over a finite grid.
The fixed-matrix experiment tests \eqref{eq:instance} directly.
The uniform upper bound controls \eqref{eq:uniform}.

The main sweep uses $a=1/2$, $\kappa=2^{16}$, and $D=2^i$. We take $i=0,\ldots,21$ for $H=16$ and $i=0,\ldots,29$ for $H=4096$. For $H=4096$, we compute log probabilities and log errors directly to avoid underflow.
The dark horizontal line in Figure~\ref{fig:confidence} starts at the sufficient threshold from Proposition~\ref{proposition:exact}, with equality at the threshold excluded. We also test $\kappa=2^8,2^{10},2^{12},2^{14}$ at $H=16$ and $\kappa=1024$ at $H=4$.

\textit{Search and verification.} For each $(\kappa,H,D)$, we screen the geometric grid $b=2^{j/4}$ over $1\le b\le\kappa/2$. For curvature, we combine a logarithmic grid with a sine-squared grid and include both endpoints.
For $1\le\lambda\le 2b-1$, every admissible step satisfies $|1-\lambda\alpha|\le 1-\alpha$, so testing $\lambda=1$ suffices on this interval.
For the rest of the spectrum, we use 64 logarithmic and 32 sine-squared subdivisions for screening, then 160 and 80 for verification.
If the estimated maximum lies inside the grid, we add 33 logarithmically spaced points between its two neighbors.

Let $Y=\log|1-\lambda\alpha|$ and $\Psi(s)=\log\mathbb E e^{sY}$. We rank candidates using the Lugannani--Rice saddlepoint approximation \cite{lugannani1980}. We seek $n=-H/\Psi'(s)$ such that
\begin{equation*}
\begin{gathered}
\overline\Phi(r)+\phi(r)(1/w-1/r)\simeq e^{-D},\\
 r=\sqrt{2n(s\Psi'(s)-\Psi(s))},\qquad w=s\sqrt{n\Psi''(s)}.
\end{gathered}
\end{equation*}
Here $\phi$ and $\overline\Phi$ denote the standard normal density and upper tail, respectively.
For each candidate, we take the largest estimated budget across curvatures.
We retain the distribution with the smallest such maximum.
Starting at the estimated budget, we use the inversion formula in \hyperref[sec:F.2]{Appendix~F.2} at the critical curvature on the finer grid.
We find consecutive budgets $n-1,n$ at which the risk moves from above the target to at or below it.
We then check all grid points at the same $n$. We skip inversion when the computed exponential bound $e^{sH+n\Psi(s)}$ is safely below $e^{-D}$ or when the largest possible multiplier already guarantees success.
At all other points we invert directly.
If any point fails, we increase the budget and check again.
This search locates a local threshold crossing.
It assumes no global monotonicity in $n$ for a fixed distribution and does not minimize over all distributions.
The circles in Figure~\ref{fig:confidence} show the smaller of the search budget and the constant-stepsize budget.
The left panel of Figure~\ref{fig:ablation} reports separate budgets for all four distributions without switching to a constant stepsize.

\subsection{Log tail probabilities and cross-checks}\label{sec:F.2}

For $s>0$, tilt the one-step law by $dP_s=e^{sY-\Psi(s)}dP$. Write $\mu_s=\Psi'(s)$, $\sigma_n=\sqrt{n\Psi''(s)}$, and $\psi_s(v)=\mathbb E_s e^{iv(Y-\mu_s)}$. Fourier inversion of the half-line integral under this tilted law gives
\begin{equation*}
p_n(\lambda)=\frac{e^{sH+n\Psi(s)}}{\pi}
 \int_0^\infty \operatorname{Re}\!\left[
 \frac{e^{it(H+n\mu_s)/\sigma_n}\psi_s(t/\sigma_n)^n}
 {s\sigma_n+it}\right]dt .
\end{equation*}
We keep the exponential factor in the log domain.
We split the angular integral wherever the multiplier vanishes and use Gauss--Legendre quadrature with finer spacing near the endpoints.
The default settings use 192 nodes per angular segment and 144 nodes on the standardized frequency interval $[0,18]$. For $H=4$ and $D\le2$, we raise the frequency cutoff to 28. For verification, we increase the number of curvature, angle and frequency points and raise the cutoff together.

\begin{itemize}
\item In the basic sweep, grid refinement left 125 of the 126 budgets unchanged. The remaining budget increased by one step.
For weighting alone at $\kappa=65\,536,H=16,D=4096$, the original and refined budgets were 5,147,345 and 5,147,346. All 30 additional checks in the high-accuracy sweep agreed.
We recorded the results separately even when different methods used the same distribution.
\item At $H=4$ and $\kappa=256,1024$, we ran 60,000 ordinary Monte Carlo paths at each of 20 prescribed single-curvature test points.
All 20 inversion results fell within the simultaneous $95\%$ Clopper--Pearson intervals \cite{clopper1934} with a Bonferroni correction.
Tests at different times under the same distribution could reuse prefixes of the same paths.
\item We checked two more sets of points by importance sampling.
The first used 24,000 paths at each of 10 points with $H=4$. The second used points from the search at $\kappa=65\,536,H=16$. We used 10,000 paths per point at $D=1,4,16,32,64$ and 4,096 per point at $D=128,256,512$. We sampled directly from the continuous tilted angular density and computed its normalizing constant separately by adaptive quadrature.
\end{itemize}

For importance sampling, let $S_n=\sum_iY_i$ and define under the tilted law
\begin{equation*}
W=\mathbf 1_{\{S_n>-H\}}e^{-s(S_n+H)}\in[0,1],\qquad
 p_n=e^{sH+n\Psi(s)}\mathbb E_sW .
\end{equation*}
For a set of $m$ test points with $M_j$ paths at point $j$, we obtain an interval for the mean by inverting $M_j\,\mathrm{kl}(\bar W_j,\mathbb E_sW_j)\le\log(2m/0.01)$. Here $\mathrm{kl}$ is binary relative entropy.
The bound follows from the chord bound for the exponential function on $[0,1]$ and a union bound.
The simultaneous $99\%$ intervals for the two sets covered 10 of 10 and 8 of 8 numerical predictions, respectively.
The largest absolute differences in log probability were below 0.0672 and 0.1536, respectively.
At $D=512$ in the second set, inversion gave $-512.009$ and importance sampling gave $-512.163$. These intervals account only for sampling error.
They give no guarantee for quadrature error, curvature discretization, or untested extreme confidence levels.

\subsection{Finite-step lower bounds for all IID distributions}\label{sec:F.3}

The matrix lower bound in Figure~\ref{fig:confidence} is the maximum of three necessary budgets.

\textit{Alternation bound.} For each $n<N_{\mathrm{Ch}}$, \hyperref[sec:C]{Appendix~C} constructs a fixed matrix problem on which every path fails.
For this part of the curve, we use \eqref{eq:chebyshev} alone, without the additional restriction in \eqref{eq:parity-gap}.

\textit{Integral bound.} Projecting a normalized stepsize $x$ onto $[a_0,1]$, where $a_0=1/\kappa$, cannot increase the absolute multiplier at any curvature.
Write $\delta=e^{-D}$. For each $q\ge1$, let
\begin{equation*}
\begin{gathered}
u=\sqrt{a_0+(1-a_0)/q},\\
 L_q=-\log(\delta+(1-\delta)e^{-qH}),\\
 W_q=2\operatorname{asinh}\sqrt{q/(\kappa-1)}
       +2\delta\log\frac{1+u}{u+\sqrt{a_0}} .
\end{gathered}
\end{equation*}
A necessary condition for the pointwise guarantee is
\begin{equation}
\label{eq:numerical-lower}
\frac{(1-\delta)H}{n}+(1-1/q)(1-e^{-L_q/n})\le W_q .
\end{equation}
Take the inverse curvature $y=a_0+(1-a_0)\sin^2(\theta/2)$. Give the uniform angular measure $d\theta/\pi$ the density $qu/(1+(q-1)y)$. For $r=(1-u)/(1+u)$, this density is the Poisson kernel $(1-r^2)/(1-2r\cos\theta+r^2)$, so $\mathbb E\cos(j\theta)=r^j$. Write $x=a_0+(1-a_0)\sin^2(\phi/2)$. Expanding the logarithms in cosine series and integrating gives
\begin{equation*}
\begin{gathered}
\mathbb E\log|y-x|=\log\!\left[\frac{1-a_0}{4}(1-2r\cos\phi+r^2)\right],
 \\ \mathbb E\log y=2\log\frac{u+\sqrt{a_0}}{1+u}.
\end{gathered}
\end{equation*}
Subtracting and simplifying yields
\begin{equation*}
\mathbb E_y\log|1-x/y|=\log(1+(q-1)x)-2\operatorname{asinh}\sqrt{q/(\kappa-1)}.
\end{equation*}
At fixed $y$, the log error is at most $-H$ on successful paths and at most $n\log(1/y)$ on all other paths.
Integrating first over $y$ and then over the stepsizes gives $\mathbb E_x\log(1+(q-1)x)\le W_q-(1-\delta)H/n$. At $\lambda=1$, the IID assumption also gives $(\mathbb E_x(1-x)^q)^n\le e^{-L_q}$. Finally, the inequality
\begin{equation*}
\log(1+(q-1)x)\ge(1-1/q)(1-(1-x)^q)
\end{equation*}
gives \eqref{eq:numerical-lower}. To verify the inequality, differentiate both sides and use $(1-x)^{1-q}\ge 1+(q-1)x$.

We test $q=1$ and 300 geometrically spaced values of $q$ in the interval $[1.001,\max(2,2D/H)]$. The left side of \eqref{eq:numerical-lower} decreases with $n$, so we use bisection to find the smallest integer that meets all these necessary conditions.
Testing finitely many values of $q$ suffices to obtain a lower bound.

\textit{Endpoint bound.} Let $n_0$ be as in Section~\ref{sec:2.6}. At least one of the two closed half-lines with endpoint $2/(1+\kappa)$ has probability at least $1/2$. If $n<n_0$, a fixed endpoint fails whenever all steps lie on that side, an event of probability at least $2^{-n}$. Hence $N_{\mathrm{pt}}\ge\min(n_0,\lceil D/\log2\rceil)$. The constant stepsize gives $N_{\mathrm{all}}\le n_0$. The bounds agree for $D>(n_0-1)\log2$.

\subsection{An upper bound over the spectrum and all subsequent iterations}\label{sec:F.4}

Partition $[2b-1,\kappa]$ into short intervals.
Use $\lambda=1$ to represent $[1,2b-1]$ and treat this point as the interval $[1,1]$. For each interval $I=[l,r]$, define
\begin{equation*}
A_I(Z)=\max\{|1-l/(bZ)|,|1-r/(bZ)|\},\qquad
 M_I(s)=\mathbb E A_I(Z)^s .
\end{equation*}
Convexity of the absolute value makes $A_I$ a bound for the entire interval.
If $s_I>0$ and $M_I(s_I)<1$, then $\prod_{i=1}^j A_I(Z_i)^{s_I}$ is a nonnegative supermartingale.
Applying Ville's inequality from step $n$ onward and taking a union bound gives
\begin{equation}
\label{eq:numerical-upper}
\Pr\!\left\{\sup_{j\ge n}\sup_{\lambda\in[1,\kappa]}|P_j(\lambda)|>e^{-H}\right\}
 \le\sum_I e^{s_IH} M_I(s_I)^n .
\end{equation}
This bound covers the continuous spectrum and all future iterations.
The exponents affect only its tightness.
We subdivide in log coordinates using a sine-squared map, with $\max(8,\lceil256\log(\kappa/(2b-1))\rceil)$ intervals.
For the choice of $s_I$, we provisionally assign half the failure probability to $\lambda=1$ and divide the rest equally among the other intervals. For each share $\delta_I$, we use quadrature to approximately minimize $(sH+\log(1/\delta_I))/(-\log M_I(s))$ over positive $s$ with $M_I(s)<1$.
We then fix the exponents, bound the moments as described below, and test the sum in \eqref{eq:numerical-upper} directly.
The blue line in Figure~\ref{fig:confidence} takes the smaller of the budget required by \eqref{eq:numerical-upper} and $n_0$.

We split at $Z=r/(2b)$ and $Z=(l+r)/(2b)$, clipping points outside the support to the endpoints.
On each segment, the endpoint that determines $A_I$ and the sign of $A_I^s-1$ are fixed.
With $X=1/Z$, the function $A_I$ is nonnegative and affine in $X$ on each segment.
Under the uniform angular parametrization, an antiderivative of $X$ is
\begin{equation*}
\frac{2}{\sqrt{\kappa/b}}\arctan\!\big(\sqrt{\kappa/b}\tan(\theta/2)\big).
\end{equation*}
We divide each angular segment into 512 subintervals using the same sine-squared spacing.
For $0<s\le1$, we use Jensen's inequality for $A_I^s$. For $s>1$, we use the chord joining the two endpoint values.
In both cases, the mean of $X$ on the subinterval gives an upper bound on the integral.
The weight increases with the angle.
To bound $w(A_I^s-1)$, we use the right endpoint weight on positive segments and the left endpoint weight on negative segments.
If the resulting upper bound $U$ on the integral is negative, an upper bound $V$ on the integral of the weight gives $M_I(s)\le1+U/V$. We also divide an upper bound on the integral of $wA_I^s$ by a lower bound on the integral of the weight and take the smaller valid estimate.
We add $10^{-12}$ to the log moment on each curvature interval.
These inequalities hold in real arithmetic.
We computed the reported values in floating point without interval certification by outward rounding.

\subsection{Finite parameter values and fitting ranges}\label{sec:F.5}

To separate accuracy and confidence, we also fix $b=1,a=1/2$ and $\kappa=65\,536$. In addition to the cases in Table~\ref{tab:accuracy}, at $H=16$ the budgets are 3,848 steps for $D=1$ and 18,921 steps for $D=16$.

For $H=4096$, the scalar grid estimates in Figure~\ref{fig:confidence}(a) have fitted slopes of 0.162 over $1\le D\le H$ and 0.041 over $1\le D\le16$. The curve is flatter inside the first regime and rises near the transition.

We use the same search procedure for different fitting ranges in the intermediate regime.
The slopes in Table~\ref{tab:ranges} are descriptive.
We do not treat points on deterministic numerical curves as independent random samples.

\setcounter{table}{0}\begin{table}[!htb]
\centering\small
\caption{Effect of the fitting range on the estimated slopes.}\label{tab:ranges}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrrr}
\toprule
 & \multicolumn{2}{c}{$H=16$} & \multicolumn{2}{c}{$H=4096$}\\ \cmidrule(lr){2-3}\cmidrule(lr){4-5} $D/H$ range & Pointwise & Uniform bound & Pointwise & Uniform bound \\
\midrule
1--256 & 0.529 & 0.456 & 0.515 & 0.505 \\
2--256 & 0.522 & 0.474 & 0.512 & 0.498 \\
4--256 & 0.509 & 0.478 & 0.501 & 0.489 \\
2--512 & 0.504 & 0.465 & 0.496 & 0.485 \\
1--2048 & 0.482 & 0.437 & 0.473 & 0.467 \\
\bottomrule
\end{tabular}}
\end{table}

For $H=16$ and $2\le D/H\le\sqrt\kappa$, the fitted pointwise slopes for $\kappa=256,1024,4096,16384,65536$ are $0.267,0.375,0.432,0.482,0.522$, respectively.
At smaller condition numbers, the intermediate range is narrower and the constant stepsize becomes competitive sooner.
In a separate check, we fit $\log n$ against $\log\kappa$ for the five condition numbers along $D=1,H\sqrt\kappa,\kappa H$. The respective slopes are $0.533,0.857,1.000$, compared with the predicted orders $0.5,0.75,1$. The second path still shows a clear finite-scale deviation.

\subsection{Fixed-matrix experiment}\label{sec:F.6}

We update all nine components of the initial error $(1/3,\ldots,1/3)$ together.
On each path, we accumulate $S_j(\lambda)=\sum_{i=1}^j\log|1-\lambda\alpha_i|$ and evaluate the following expression using the log-sum-exp formula.
\begin{equation*}
\log\frac{\|x_j-x^\star\|_2}{\|x_0-x^\star\|_2}
 =\frac12\log\!\left(\frac19\sum_{k=0}^8 e^{2S_j(10^{k/2})}\right).
\end{equation*}
This preserves the dependence across directions induced by the shared stepsizes on each path.
We used seed 2027010311 and separate random streams for different parameter settings.
Each row in Table~\ref{tab:matrix} uses 100,000 independent paths.
The four times in a row share path prefixes.
For all 16 cells, we construct Clopper--Pearson intervals \cite{clopper1934} with tail probability $0.05/(2\times16)$ on each side.
The Bonferroni correction gives simultaneous coverage of at least $95\%$. We report failure rates only at the prescribed times and do not use them to infer the smallest feasible budget.

\begin{table}[!htb]
\centering\small
\caption{Empirical failure rates on the fixed nine-dimensional quadratic.}\label{tab:matrix}
\medskip
\setlength{\tabcolsep}{7pt}
\fitpaper{\begin{tabular}{lrrrr}
\toprule
Distribution & 1,000 steps & 2,000 steps & 2,500 steps & 3,000 steps \\
\midrule
Original arcsine & 67.642\% & 58.831\% & 55.458\% & 52.746\% \\
Cap only & 56.803\% & 45.624\% & 42.169\% & 38.955\% \\
Weight only & 9.435\% & 0.966\% & 0.303\% & 0.098\% \\
Cap and weight & \textbf{3.331\%} & \textbf{0.163\%} & \textbf{0.037\%} & \textbf{0.008\%} \\
\bottomrule
\end{tabular}}
\end{table}
\end{document}